\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Baum--Connes map with coefficients and free actions},
  pdfauthor={Qingyun Zeng},
  pdfsubject={Cokernels of the reduced Baum--Connes map for free actions},
  pdfkeywords={Baum--Connes conjecture with coefficients, reduced assembly, free actions, crossed products, expander graphs},
  pdflang={en}
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{defn}[thm]{Definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\makeatletter
\AddToHook{env/enumerate/before}{\if@inlabel\leavevmode\fi}
\makeatother

\newcommand{\C}{{\mathbb{C}}}
\newcommand{\R}{{\mathbb{R}}}
\newcommand{\Q}{{\mathbb{Q}}}
\newcommand{\Z}{{\mathbb{Z}}}
\newcommand{\N}{{\mathbb{N}}}

\newcommand{\Adj}{\operatorname{Adj}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\im}{\operatorname{Im}}
\newcommand{\coker}{{\operatorname{Coker}}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\Cay}{\operatorname{Cay}}

\newcommand{\EG}{\underline E}
\newcommand{\one}{\mathbf 1}

\newcommand{\Top}{\mathcal{T}}
\newcommand{\Ana}{\mathcal{F}}
\newcommand{\Def}{\mathcal{D}}

\newcommand{\id}{\operatorname{id}}

\newcommand{\Kc}{\mathcal K}
\newcommand{\cir}{\mathbb T}
\newcommand{\rt}{\rtimes_{\!r}}
\newcommand{\tens}{\otimes_{\min}}

\newcommand{\cst}{\mathcal C}

\makeatletter
\renewcommand{\l@part}{\@tocline{-1}{4pt}{0pt}{}{\bfseries}}
\makeatother

\begin{document}

\title[The Baum--Connes map with coefficients]{The Baum--Connes map\\
with coefficients and free actions}

\author{Qingyun Zeng}
\address{Department of Mathematics,
  University of Pennsylvania, Philadelphia, PA 19104}
\email{qze@math.upenn.edu}
\thanks{AI tools helped develop the constructions, draft and check proofs, and edit the exposition.}

\date{December 19, 2026}

\begin{abstract}
We construct a free action of a discrete group \(G\) on a compact
metrizable space \(X\) for which the reduced Baum--Connes map with
coefficient \(C(X)\) has cokernel of countably infinite rational
dimension in both degrees. The action preserves a probability measure.
The group is torsion-free, two-generated and \(C^*\)-simple, with
integral cohomological dimension two. The cokernel retains this
dimension for the diagonal action on \(C(X)\otimes D\) for every
separable unital \(G\)-algebra \(D\) whose unit has infinite order in
\(K_0(D)\). We detect the missing classes by following the ranks of
graph projections through two mapping cones. For a fixed second
countable locally compact group we also show that surjectivity in
degree zero for all separable unital coefficients implies bijectivity
in both degrees for all separable coefficients.
\end{abstract}

\maketitle
\vspace{-1.5\baselineskip}
\setcounter{tocdepth}{1}
\begingroup
\fontsize{9}{10.5}\selectfont
\tableofcontents
\endgroup
\setcounter{tocdepth}{2}
\newpage

\part{Introduction}
\section{Free actions and the Baum--Connes conjecture with coefficients}
\label{sec:intro}

Let a countable discrete group \(G\) act freely on a compact
metrizable space \(X\). Is every class in \(K_i(C(X)\rt G)\) the
index of an equivariant cycle on a proper \(G\)-space? This is the
surjectivity question for the reduced Baum--Connes map with
coefficient \(C(X)\). Theorem~\ref{thm:free} gives an action
preserving a probability measure for which the cokernel has
countably infinite rational dimension in both degrees.

For a second countable locally compact Hausdorff group \(G\)
and a separable \(C^*\)-algebra \(A\) with a strongly continuous
\(G\)-action, the assembly map is the analytic index
\begin{equation}
\label{eq:assembly}
 \mu_i^G(A):\
 K_i^{\rm top}(G;A)=
 \varinjlim_{V\subset\EG G} KK_i^G(C_0(V),A)
 \longrightarrow K_i(A\rt G),\qquad i=0,1 .
\end{equation}
Here \(\EG G\) is the classifying space for proper actions,
\(V\) runs over \(G\)-compact proper supports, and \(\rt\)
denotes the reduced crossed product. We use the formulation of
Baum, Connes and Higson \cite{BCH94}; see also \cite[\S4]{GJV}
and \cite[Definitions~7.16--7.17]{Valette}.

The Baum--Connes conjecture with coefficients for \(G\) asks
whether \eqref{eq:assembly} is an isomorphism for every \(A\)
in both degrees. Higson, Lafforgue and Skandalis \cite{HLS}
showed that surjectivity can fail.

In \emph{Simultaneous traces} \cite[Theorem~IV]{Simultaneous}
we used the canonical trace on \(C_r^*G\) to detect classes
outside the image for the trivial coefficient \(A=\C\) in
degree zero, assuming rationality on assembled classes. Here
we use ranks of graph projections to detect classes in both
degrees for \(A=C(X)\). The same free action works for every
auxiliary coefficient \(D\) in Theorem~\ref{thm:free}.

\section{How rank detects a missing class}
\label{sec:motivations}

Suppose \(G\) is discrete. For a finite connected graph on
\(n\) vertices the projection onto the constants has matrix
entries \(1/n\) and rank one. The entries tend to zero as
\(n\) increases, while the rank is unchanged. For graphs of uniformly bounded
degree placed in \(G\) as in Definition~\ref{def:placement},
a common spectral gap puts all these projections in a single
reduced crossed product. Taking the quotient of the
coefficients by sequences tending to zero kills the projection,
yet infinitely many nonzero ranks cannot come from that ideal.

The commutative translation coefficient
\(\ell^\infty(\N,c_0(G))\) occurs in the examples of
\cite{HLS}; see \cite[Theorem~9.3]{GJV}. The argument of
\cite[Theorems~9.12--9.13]{GJV} uses a product of matrix
algebras and two mapping cones with trivial action. We apply
the two cones to a separable translation-invariant subalgebra
of \(\ell^\infty(\N,c_0(G))\) and its quotient, and follow individual
classes through the two cones. The rank computation persists
on tensoring the coefficient with another action. This permits
us both to impose freeness on a compact space and to choose
this space before the auxiliary action is given.

There is a different reason to change coefficients. A kernel
element of \eqref{eq:assembly} comes from a class on some
proper support \(V\). Assembly for \(C_0(V)\) is an isomorphism.
By taking the cone of a representative on \(V\), we recover
the given kernel class from a cokernel class in the opposite
degree (Proposition~\ref{prop:triangle}).

\section{Main results}
\label{sec:summary}

Write \(\Def_i(A)=\coker\mu_i^G(A)\), omitting \(G\) when fixed,
and write \(M_{\Q}=M\otimes_{\Z}\Q\) for abelian groups.

\begin{theorem}
\label{thm:all-coeff}
For any fixed \(G\) as above the following are equivalent:
\begin{enumerate}
\item \(\mu_i^G(A)\) is an isomorphism in both degrees for every
separable \(G\)-algebra \(A\).
\item \(\mu_0^G(A)\) is onto for every separable \emph{unital}
\(G\)-algebra \(A\).
\end{enumerate}
The equivalence also holds after rationalization.

If \(G\) admits a compact open subgroup, then for each \(A\)
there exists a separable \(G\)-algebra \(N\) such that
\(K_*(N\rtimes U)=0\) for every compact open subgroup \(U\)
and
\begin{equation}
\label{eq:criterion}
 0\longrightarrow\Def_i(A)\longrightarrow K_i(N\rt G)
 \longrightarrow\ker\mu_{i-1}^G(A)\longrightarrow0
 \qquad(i=0,1).
\end{equation}
Consequently it suffices to test vanishing of \(K_*(N\rt G)\)
on coefficients with the indicated local vanishing. For the
rational conjecture one may still use the integral local
condition and test rational vanishing of the target.
\end{theorem}

For the next result \(G\) is discrete, so the compact open
subgroups are exactly the finite ones.

\begin{theorem}
\label{thm:free}
There exist a torsion-free two-generated group \(G\) of
integral cohomological dimension two, a compact metrizable
\(G\)-space \(X\), and an invariant open subset \(Z\subset X\)
with the following properties.
\begin{enumerate}
\item \(C_r^*G\) is simple with unique tracial state. The action
on \(X\) is free and admits an invariant probability measure.
\item For every separable \(G\)-algebra \(D\) the proper source
for \(C_0(Z)\otimes D\) is zero in both degrees.
\item If \(D\) is unital and \([1_D]\) has infinite order in
\(K_0(D)\), then for \(A=C_0(Z)\otimes D\) and \(A=C(X)\otimes D\),
with diagonal actions,
\[
       \dim_{\Q}\Def_0(A)_{\Q}
       =\dim_{\Q}\Def_1(A)_{\Q}=\aleph_0 .
\]
In each case the cokernel contains a copy of
\(\bigoplus_{k\ge1}\Z\) in each degree, represented by
classes with the following property: no nonzero finite
integral combination lifts from the \(K\)-theory of any
exact crossed product as in Lemma~\ref{lem:cones}.
\end{enumerate}
\end{theorem}

Taking \(D=\C\) in Theorem~\ref{thm:free} gives the coefficient
\(C(X)\), with its nontrivial action. The nonlifting assertion
explains why the same classes do not give a counterexample with
the reduced completion replaced by an exact one. In particular
the construction is distinct from the question for the minimal
exact Morita-compatible completion \cite{BGW}.

We next ask about classes from the scalar algebra. For a countable
discrete group let \(\tau_G\) denote its regular trace. We specify
two inputs for this part only.

\begin{description}
\item[\textup{(T)}] For every countable discrete \(G\),
\(\tau_{G,*}(\im\mu_0^G(\C))\subseteq\Q\).
\item[\textup{(S)}] There is a countable group \(H_0\) with a
projection \(p\in C_r^*H_0\) whose regular trace \(s\) is
transcendental.
\end{description}

Condition \textup{(T)} is the consequence of L\"uck's trace
theorem \cite[Theorem~0.3]{Luck02} used in
\cite[\S9.1]{Yu26}: the subring obtained by inverting orders of
finite subgroups lies in \(\Q\). The construction of
\cite{OpenAI26} concerns an irrational projection trace.
Condition \textup{(S)} follows from the prescribed-trace statement
of \cite[Theorem~1.1]{Yu26} by choosing any transcendental number
in \((0,1)\). We state the dependence explicitly; we do not
reprove either input.

\begin{theorem}
\label{thm:trace}
For countable discrete \(G\), a homomorphism \(h:G\to\Z\)
induces an integral winding operation on the reduced target
taking assembled classes to assembled classes in the opposite
degree. Suppose \textup{(T)} holds. For a separable unital
\(G\)-algebra \(A\) with an invariant tracial state, set
\(P=A\rtimes_{\max}G\) and let \(E_A:A\rt G\to A\) denote
the identity coefficient. For every rationally assembled
even class \(x\) there is a single \(y\in K_0(P)_{\Q}\) such that
\[
        (\theta|_A\circ E_A)_*(x)=\theta_*(y)
                     \qquad (\theta\in T(P)).
\]
Here \(T(P)\) denotes all tracial states. The corresponding
test for any unital covariant pair follows by applying its
integrated homomorphism to \(y\).
\end{theorem}

\begin{theorem}
\label{thm:both}
Under \textup{(S)} and \textup{(T)} there is a two-generated
\(C^*\)-simple group \(G\) with unique tracial state
on \(C_r^*G\) and an epimorphism \(h:G\to\Z\) such that
the scalar reduced assembly cokernel has countably infinite
rational dimension in each degree. In each degree one
independent family remains independent modulo rational
assembly under the unit map to \(C(Y)\rt G\), for every
nonempty compact metrizable \(\Z\)-space \(Y\) with the
action pulled back by \(h\).
\end{theorem}

The group in Theorem~\ref{thm:both} may have torsion.
Neither \textup{(S)} nor \textup{(T)} occurs in the proof of
Theorem~\ref{thm:free}.

\section{Proof strategy}
\label{sec:organization}

\textbf{Part~2} gives the two exact sequences controlling
the change of coefficient. In \textbf{Part~3} we construct the
two cones from a sequence of graphs and prove the uniform
assertion about tensoring by \(D\). In \textbf{Part~4} we
build the graphs and the group, compute its cohomological
dimension and prove Theorem~\ref{thm:free}. We also give a
nondiscrete example. Sections~\ref{sec:finite-graphs}--\ref{sec:diagrams} include the
graph construction, labelling and lifted-path argument of
\cite[\S\S5--7]{Simultaneous}. The integral cycle calculation
in Section~\ref{sec:cycles} uses these same labelled graphs.
\textbf{Part~5} treats winding, traces
and their limitations, and proves Theorem~\ref{thm:both}.
Proposition~\ref{prop:invisible} explains why these tests miss
the particular classes of Theorem~\ref{thm:free}.

\part{Testing the assembly map}
\label{part:testing}

\section{Changing the coefficient}
\label{sec:comparison}

Fix \(G\) as in \eqref{eq:assembly}. We abbreviate the two sides of
assembly, its image and its cokernel by
\[
 \begin{aligned}
  \Top_i(A)&=K_i^{\rm top}(G;A),&\quad \Ana_i(A)&=K_i(A\rt G),\\
  I_i(A)&=\im\mu_i(A),&\quad \Def_i(A)&=\Ana_i(A)/I_i(A).
 \end{aligned}
\]
Throughout, \(i\) is taken modulo two, and \(\Sigma A=C_0((0,1),A)\)
with trivial action on the interval. Tensor products are spatial
unless otherwise indicated. We use complex operator \(K\)-theory
and the triangulated Kasparov category of separable \(G\)-algebras
\cite{Blackadar98,MN}. In particular an arrow between coefficients
in a distinguished triangle is allowed to be an element of
\(KK^G\), not necessarily an algebra homomorphism.

We recall the facts about assembly that we need. On a proper
\(G\)-compact support \(V\) a class \(x\in KK_i^G(C_0(V),A)\)
has assembly
\begin{equation}
\label{eq:cutoff}
 [p_V]\otimes_{C_0(V)\rt G} j_r^G(x),
\end{equation}
where \(p_V\) denotes the cut-off projection and \(j_r^G\) is
reduced descent. We use locally compact second countable supports,
or equivalently their images in the direct limit defining the proper
source. Both functors are homological on distinguished triangles:
for \(\Top\) this follows from representability on each support and
exactness of filtered colimits; for \(\Ana\) we use triangulated
descent and ordinary \(K\)-theory. In particular there is no
assumption here of exactness of the reduced crossed product on
arbitrary extensions. Since descent preserves Kasparov products,
\eqref{eq:cutoff} is natural in \(KK^G\), also for the suspended
morphisms in the exact sequences.

We use the theorem of Chabert, Echterhoff and Meyer
\cite{CEM,GJV,Valette}: assembly is an isomorphism for a proper
coefficient. We only need it for \(C_0(V)\), its suspensions
and countable direct sums of these algebras. The latter are
function algebras of countable disjoint unions of proper spaces.
For the vanishing argument of Part~\ref{part:cone} we will
instead compute the source directly, on proper cells.

\begin{prop}
\label{prop:triangle}
Let \(P\xrightarrow{f} A\xrightarrow{b} N
\xrightarrow{c}\Sigma P\) be a distinguished triangle and
suppose that both assembly maps for \(P\) are isomorphisms.
Then there is an exact sequence
\begin{equation}
\label{eq:compare}
 0\longrightarrow \Def_i(A)\xrightarrow{\bar b}\Def_i(N)
 \xrightarrow{\rho}
 \ker\mu_{i-1}(A)\cap\im\Top_{i-1}(f)\longrightarrow 0 .
\end{equation}
The same assertion holds over \(\Q\).
\end{prop}

\begin{proof}
Here are the two segments of the long exact sequences:
\[
\begin{array}{ccccccccc}
 \Top_i(P)&\to&\Top_i(A)&\to&\Top_i(N)&\to&
 \Top_{i-1}(P)&\to&\Top_{i-1}(A)\\
 \downarrow\wr&&\downarrow&&\downarrow&&\downarrow\wr&&\downarrow\\
 \Ana_i(P)&\to&\Ana_i(A)&\to&\Ana_i(N)&\to&
 \Ana_{i-1}(P)&\to&\Ana_{i-1}(A).
\end{array}
\]
The vertical arrows are the assembly maps. We use the same
letters for the three arrows of the triangle in either row.
For \(y\in\Ana_i(N)\) put
\[
             \rho(\bar y)=f\,\mu_{i-1}(P)^{-1}cy.
\]
Adding an assembled class to \(y\) changes the right hand side
by zero, since \(fc=0\) in the top row. Its assembly is zero
by the bottom row. Conversely, if \(fv\) in the top row has
zero assembly, then \(\mu_{i-1}(P)v=cy\) for some \(y\) by
exactness, proving surjectivity onto the indicated intersection.

If \(\rho(\bar y)=0\), write
\(\mu_{i-1}(P)^{-1}cy=cw\) in the top row. Subtracting
\(\mu_i(N)w\) from \(y\) gives a class in the image of \(b\)
in the bottom row. This proves exactness in the middle since
\(cb=0\). Finally, let \(x\in\Ana_i(A)\) satisfy
\(bx=\mu_i(N)w\). Then \(\mu_{i-1}(P)cw=0\), so \(cw=0\)
and \(w=bv\) for some \(v\in\Top_i(A)\). The difference
\(x-\mu_i(A)v\) is in the bottom image of \(f\), all of which
is assembled by surjectivity for \(P\). Thus \(\bar b\) is
injective. Tensoring the diagram with \(\Q\) gives the same
argument by flatness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-coeff}, first assertion]
Assume \(\mu_0(B)\) is onto for each separable unital
\(G\)-algebra \(B\). For a nonunital \(B\) use its equivariantly
split unitization sequence. Both functors split and assembly
respects the splittings, so surjectivity passes to \(B\).
Applying this to \(\Sigma B\) gives surjectivity in degree one
as well.

Let \(x\in\ker\mu_j(A)\). Represent it on \(V\) by
\(a\in KK_j^G(C_0(V),A)\). Set \(P=\Sigma^j C_0(V)\) and
view \(a\) as a degree-zero arrow \(f:P\to A\). Then
\(x\in\im\Top_j(f)\): use the class on \(V\) corresponding
by suspension to the identity of \(C_0(V)\). Its product with
\(f\) is \(a\), choosing the two inverse suspension
identifications. Complete \(f\) to a triangle as in
Proposition~\ref{prop:triangle}. The group \(\Def_{j+1}(N)\)
is zero by the surjectivity just proved, so \(x=0\) by
\eqref{eq:compare}. The converse is immediate.

For the rational statement, clear the denominators of a source
class to choose an integral representative before applying
the same argument in the rationalized diagram. The representative
need only have zero assembly \emph{after} rationalization.
\end{proof}

\begin{rem}
\label{rem:countable}
To include a specified countable list of source classes in
\(\im\Top_*(f)\), take the direct sum of the corresponding
\(P\)'s. Their arrows give a single morphism by the coproduct
property in \(KK^G\). Each chosen class is obtained by first
including its own summand. This observation does not require
countability of the entire topological source.
\end{rem}

\section{Testing on compact open subgroups}
\label{sec:telescope}

Suppose now that \(G\) has a compact open subgroup \(V\).
This includes all totally disconnected groups under our standing
hypotheses, by van Dantzig's theorem. It also includes
\(G=\Gamma\times K\) with \(\Gamma\) discrete and \(K\) compact,
even when \(K\) is connected. For a compact open \(U\) put
\[
 P_U=C_0(G/U),\qquad L_{U,i}(B)=K_i(B\rtimes U).
\]
Full and reduced crossing by \(U\) agree. Open subgroup induction
in the first variable and compact Green--Julg give
\begin{equation}
\label{eq:orbit}
 KK_i^G(P_U,B)=KK_i^U(\C,B|_U)=L_{U,i}(B).
\end{equation}

\subsection{The proper supports}

Every compact subgroup \(J\) is contained in a compact open one.
The normalizer of \(V\) is open, so the compact group \(J\)
has only finitely many conjugates of \(V\). Their intersection
\(W\) is compact open, normalized by \(J\); now take \(JW\).
There are countably many compact open subgroups, since each is
a finite union of sets in a countable basis, and each coset space
\(G/U\) is countable.

Use the proper \(G\)-CW model which is the infinite join of copies
of \(\coprod_U G/U\), with the weak topology and distinct factor
labels. A simplex stabilizer fixes every vertex of the simplex,
so is compact open. For compact \(J\) each factor has a fixed
vertex. In the fixed subcomplex every finite subcomplex can be
coned to such a vertex in an unused factor. Hence this nonempty
CW complex is contractible, by compactness of sphere images and
the CW Whitehead theorem. This is the fixed point criterion for
a classifying proper \(G\)-CW model.

Supports with finitely many cell orbits are cofinal by compactness
in the quotient CW complex. Each such support is locally finite.
Indeed, at a fixed vertex there are only finitely many incident
simplices from any one orbit, since the simplex stabilizer is
open in the compact vertex stabilizer. We use the proper cellular
model of the assembly domain, taking \(C_0\) only on these
locally compact supports.

\begin{lem}
\label{lem:cells}
If \(L_{U,*}(B)=0\) for every compact open \(U\), then
\(\Top_*(B)=0\). The same holds after rationalization. Also
\(L_{U,*},\Top_*,\Ana_*\) take countable coproducts to direct sums.
\end{lem}

\begin{proof}
On a cell orbit the relative group is a shift of \eqref{eq:orbit}.
The pair sequence gives vanishing by induction over each finite
support and then passage to the direct limit. For additivity,
reduced crossing commutes with \(c_0\)-sums of invariant
summands. Finite subsums have the direct-sum regular norm, and
coordinate truncations of a compactly supported continuous
function converge uniformly on its support, hence in integrated
norm. Use additivity of \(K\)-theory for \(L_U\) and \(\Ana\).
For \(\Top\), compare the direct sum of the pair sequences with
the sequence for the coproduct, starting on the orbits. The
five lemma gives the result on finite supports and filtered
colimits commute with direct sums.
\end{proof}

\subsection{The telescope}

\begin{proof}[Proof of Theorem~\ref{thm:all-coeff}, second assertion]
Start with \(A_0=A\). For each compact open \(U\), each \(i=0,1\)
and each nonzero class of \(L_{U,i}(A_n)\), take a summand
\(\Sigma^i P_U\) with its corresponding arrow to \(A_n\).
There are only countably many summands. Indeed \(A_n\rtimes U\)
is separable and the two \(K\)-groups of a separable algebra
are countable: in each matrix size over its unitization the
spaces of projections and unitaries are second countable, and
sufficiently close projections or unitaries are homotopic.
Pass to all matrix sizes, differences and the kernel for
unitization.

Let \(R_n\) be this coproduct. The arrow \(R_n\to A_n\) is
surjective on all the tests \eqref{eq:orbit} by construction:
the inclusion of each summand maps to its specified class.
Complete it to a triangle
\[
 R_n\longrightarrow A_n\xrightarrow{a_n}A_{n+1}
                       \longrightarrow\Sigma R_n.
\]
Thus \(a_n\) induces zero on every \(L_{U,*}\).
Take the telescope triangle
\begin{equation}
\label{eq:tel}
 \bigoplus_{n\ge0}A_n\xrightarrow{1-s}\bigoplus_{n\ge0}A_n
       \longrightarrow N\longrightarrow\Sigma\bigoplus_{n\ge0}A_n ,
\end{equation}
where \(s\) sends summand \(n\) to summand \(n+1\) by \(a_n\).
All objects are in the separable category. For any of the functors
\(J\) in Lemma~\ref{lem:cells}, \(J_i(N)=\varinjlim_n J_i(A_n)\).
In both degrees \(1-s_*\) on the direct sum is injective by
successive examination of the coordinates starting at zero, and
its cokernel is the direct limit. In particular \(L_{U,*}(N)=0\)
and thus \(\Top_*(N)=0\). We have not assumed that a single
\(a_n\) vanishes on a whole finite support.

To compare both sides of assembly let \(f_n:A\to A_n\)
be the composite, with \(f_0=1_A\). Choose triangles
\[
 A\xrightarrow{f_n} A_n\longrightarrow Q_n
                 \xrightarrow{\partial_n}\Sigma A,\qquad Q_0=0 .
\]
For \(f_n,a_n\) the octahedral axiom gives a morphism to the
next triangle, identity on \(A,\Sigma A\), with middle arrows
\(a_n,q_n\), and a triangle
\[
 Q_n\xrightarrow{q_n} Q_{n+1}\longrightarrow\Sigma R_n
                   \longrightarrow\Sigma Q_n,
 \qquad \partial_{n+1}q_n=\partial_n .
\]
This is an inductive choice of one diagram at a time and does
not require functorial cones. Assembly is an isomorphism for
\(R_n\) by the proper-coefficient theorem. The two exact
homology sequences of this last triangle show inductively
that it is an isomorphism for all \(Q_n\).

In the direct limit of the topological sequences for \(f_n\),
the boundary identifies \(\varinjlim_n\Top_i(Q_n)\) with
\(\Top_{i-1}(A)\), since \(\varinjlim_n\Top_*(A_n)=0\).
The isomorphisms on \(Q_n\) identify the same group with
\(\varinjlim_n\Ana_i(Q_n)\). Under these identifications the
analytic boundary is precisely \(\mu_{i-1}(A)\), by naturality.
The analytic limit sequence thus reads
\[
 \Top_i(A)\xrightarrow{\mu_i(A)}\Ana_i(A)
 \longrightarrow\Ana_i(N)
 \longrightarrow\Top_{i-1}(A)\xrightarrow{\mu_{i-1}(A)}
 \Ana_{i-1}(A).
\]
This proves \eqref{eq:criterion}. If every locally vanishing
coefficient has zero analytic groups, apply this to \(N\).
Conversely, if assembly is always onto, apply
Lemma~\ref{lem:cells}. Over \(\Q\) the same proof works even
if we test rational vanishing of the analytic groups only on
coefficients with \emph{integral} local vanishing, since \(N\)
already has the latter property.
\end{proof}

\begin{example}
For compact \(G\) one of the tests is \(U=G\), and the criterion
agrees with Green--Julg. For a torsion-free discrete group the
only test is \(K_*(B)=0\). For \(G=\R\) there is no compact
open subgroup, so the preceding construction of the proper
model is unavailable. Proposition~\ref{prop:triangle} still applies.
\end{example}

\part{A free action with missing classes}
\label{part:cone}

\section{Two mapping cones}
\label{sec:cones}

Until the last subsection of Part~\ref{part:graphs} let \(G\)
be countable discrete. Write \(A_r=A\rt G\) in this part.
The following construction is the equivariant version of the
double cone in \cite[Theorem~9.13 and Lemma~9.16]{GJV}.
We give the maps explicitly to keep track of particular classes.

For an equivariant homomorphism \(f:A\to B\) set
\[
 C_f=\{(a,c)\in A\oplus C_0([0,1),B):c(0)=f(a)\}.
\]
This is a concrete mapping cone, with triangle
\(\Sigma B\to C_f\to A\to B\). Thus it is a rotation of
the triangle used for an arrow in Proposition~\ref{prop:triangle}.
No nondegeneracy assumption on \(f\) is made.

\begin{lem}
\label{lem:cones}
There is a natural identification \((C_f)_r=C_{f_r}\).
The same holds with \(r\) replaced by any exact crossed-product
functor \(\nu\) between full and reduced, functorial for all
equivariant homomorphisms.
\end{lem}

\begin{proof}
Reduced crossing preserves inclusions. Indeed a faithful
representation of a larger coefficient restricts, on its
essential subspace, to a faithful representation of the
smaller one. The corresponding regular representations compute
the two norms; on the remaining subspace all the smaller
coefficients act by zero. This argument also gives the direct
sum formula. For an interval \(J\) with the trivial action,
\[
 C_0(J,B)\rt G=C_0(J,B_r).
\]
Use point evaluations to compute the supremum of the fiber
norms in the regular representation, then density of finite
sums of continuous scalar functions times crossed polynomials.

The inclusion defining \(C_f\) now gives an isometry into
\(C_{f_r}\). For \((a,c)\in C_{f_r}\) the pair
\((a,(1-t)f_r(a))\) is in the range, first for finite sums
by lifting each coefficient, then by continuity. The remainder
lies in \(\Sigma B_r\), also in the range. This proves the
first assertion without exactness of \(G\).

For \(\nu\), first verify the interval formula. The central
nondegenerate \(C_0(J)\)-action on the full crossed product
passes to its quotient. At \(t\in J\) the ideal of functions
vanishing there generates precisely the image of the crossed
ideal with coefficient \(C_0(J\setminus\{t\},B)\), by scalar
cut-offs on finite sums. Exactness identifies the fiber with
\(B\rtimes_\nu G\). Norms are the suprema of the fiber norms:
in an irreducible representation the central action is evaluation
at a point. The continuous-function description follows on finite
sums and then by density. Now the projections of \(C_f\) to the
two coordinates give a morphism from the crossed extension
of \(\Sigma B\to C_f\to A\) to the cone extension for \(f_\nu\).
On the ideal and the quotient the maps are isomorphisms, so the
same is true in the middle.
\end{proof}

Consider an equivariant extension and two successive cones:
\begin{equation}
\label{eq:double-cone}
 0\longrightarrow I\xrightarrow{\iota} B\xrightarrow{q} Q
 \longrightarrow0,\qquad
 C=C_q,\qquad j:I\to C,\quad j(a)=(\iota(a),0),\qquad F=C_j .
\end{equation}

\begin{prop}
\label{prop:local-cone}
We have \(\Top_*(F)=0\) and
\(K_*(F\rtimes_\nu G)=0\) for every exact functor as in
Lemma~\ref{lem:cones}. For reduced crossing there is an
exact segment
\begin{equation}
\label{eq:loop}
 K_i(I_r)\xrightarrow{j_{r,*}} K_i(C_{q_r})
 \xrightarrow{\ell} K_{i+1}(F_r)
 \longrightarrow K_{i+1}(I_r).
\end{equation}
Thus \(\ell\) is injective on any subgroup on which evaluation
into \(K_i(B_r)/\im\iota_{r,*}\) is injective.
\end{prop}

\begin{proof}
For any crossing preserving the extension in
\eqref{eq:double-cone} and the two cones, projection of the
first crossed cone to its path coordinate is onto, with kernel
the crossed copy of \(I\). Indeed one can lift the value at
zero. The quotient is contractible by moving the argument of
the path from \(t\) to \(s+(1-s)t\), \(0\le s\le1\), with
value zero at \(1\). Thus the crossed \(j\) induces an
isomorphism on \(K\)-theory and the second cone has zero
\(K\)-theory. This proves the assertion for \(\nu\).
It also applies on restriction to any finite subgroup \(U\)
with reduced crossing: every element has a finite Fourier
expansion and the extension is exact coefficient by
coefficient. Lemma~\ref{lem:cells} now gives \(\Top_*(F)=0\).

For the entire group, apply Lemma~\ref{lem:cones} and the
ordinary six-term sequence to
\(\Sigma C_{q_r}\to F_r\to I_r\).
Here \(\ell\) is suspension followed by inclusion. With positive
loops the exponential boundary sends a projection \(e\) to the
negative loop on \(j_r(e)\), using the lift
\((e,(1-t)j_r(e))\); the sign does not change the image in
\eqref{eq:loop}. Equivalently use naturality for the identity
cone in both degrees. Evaluation sends \(j_r\) to \(\iota_r\),
giving the last assertion.
\end{proof}

\section{The rank of a graph projection}
\label{sec:ghost}

\begin{defn}
\label{def:placement}
We say that a sequence of graphs admits \emph{placements} in \(G\)
if their vertices can be mapped injectively, graph by graph, into
\(G\), and each oriented edge is a left step \(x\to sx\) for
\(s\) in one fixed finite set \(S_0\subset G\).
\end{defn}

We use finite connected simple graphs with orders tending to
infinity, degrees at most \(d\) and unnormalized Laplacians
bounded below by \(\delta>0\) off the constants. Denote the
placed vertex sets by \(V_n\subset G\). There is no separation
condition between different \(V_n\)'s, and no lower bound on
the group distance between remote vertices of a graph. We
use a separate copy of \(G\) for each \(n\).

Fix pairwise disjoint infinite subsets \(J_k\subset\N\),
\(k\ge1\). In the bounded product \(\prod_n c_0(G)\), with
diagonal left translation, set \(I=\bigoplus_n c_0(G)\).
Let \(m_n=\one_{V_n}\), \(m=(m_n)_n\), and
\(m^k=(\one_{J_k}(n)m_n)_n\). Let \(b_n\) be the vertex
degree, extended by zero off \(V_n\). For \(s\in S_0\) set
\[
 a_{s,n}(y)=
 \begin{cases}
  1&\text{if }(s^{-1}y,y)\text{ is an oriented edge in }V_n,\\
  0&\text{otherwise}.
 \end{cases}
\]
Use group elements, not formal labels, in \(S_0\). Let \(B\)
be generated by \(I\) and the translates of \(m,m^k,b=(b_n)_n\)
and \(a_s=(a_{s,n})_n\). This is a separable commutative
\(G\)-algebra, with \(I\) an ideal. Use \eqref{eq:double-cone}
for \(Q=B/I\).

\begin{prop}
\label{prop:ghost}
There are orthogonal projections \(p_k\in B_r\) with
\(q_r(p_k)=0\), whose classes generate a copy of
\(\bigoplus_{k\ge1}\Z\) modulo \(\im K_0(\iota_r)\).
In particular
\[
 z_k=(p_k,0)\in C_{q_r},\qquad
 \ell[z_k]\in K_1(F_r)
\]
give an integrally independent family in the latter group.
\end{prop}

\begin{proof}
The coordinate representations \(\pi_n:B_r\to\Kc(\ell^2G)\)
are given by multiplication by the \(n\)-th coordinate and
left translation. Together they are faithful. Indeed the point
evaluations at all \((n,x)\) are faithful on \(B\), and the
regular representation induced at \((n,x)\) uses the entries
\(b_n(tx)\) on the diagonal indexed by \(t\in G\). This differs
from the one at \((n,1)\) by a right translation. Every
coefficient is compact in each coordinate. In these representations
\[
            I_r=\bigoplus_n\Kc(\ell^2G),
\]
since the norm-null condition holds first on polynomials, and
point masses and translations at each \(n\) give all matrix units.

In the unitization of \(B_r\), form
\begin{equation}
\label{eq:graph-laplacian}
 L=1+(b-m)-\sum_{s\in S_0} a_s u_s .
\end{equation}
On coordinate \(n\) this is the graph Laplacian on \(V_n\)
and the identity on the complement. In particular it is
self-adjoint with spectrum contained in
\(\{0\}\cup[\min(1,\delta),\max(1,2d)]\). The bound is uniform,
and the scalar value of \(L\) is \(1\). Thus \(p=\one_{\{0\}}(L)\)
belongs to \(B_r\). Its \(n\)-th coordinate is the projection
onto the constant line on \(V_n\). Consequently \(p_k=m^kp\)
are orthogonal projections with coordinates equal to this
projection on \(J_k\) and zero elsewhere.

The identity coefficient of \(p_k\) on each coordinate is the
diagonal of its matrix. Its norm is at most \(1/\abs{V_n}\).
Thus \(E_B(p_k)\in I\), where \(E_B:B_r\to B\) denotes the
regular conditional expectation. As \(E_Q q_r=q E_B\) and
\(E_Q\) is faithful on positives, \(q_r(p_k)=0\).
Nevertheless
\begin{equation}
\label{eq:ranks}
        \big((\pi_n)_*[p_k]\big)_n=\one_{J_k}
                   \quad\hbox{in }\prod_n\Z .
\end{equation}
Classes from \(K_0(I_r)\) have only finitely many nonzero
coordinates. A finite linear combination of these indicators
has finite support only if all its coefficients vanish. Apply
Proposition~\ref{prop:local-cone} to the first-cone lifts \(z_k\).
\end{proof}

\begin{rem}
The two algebras \(B_r/I_r\) and \((B/I)_r\) play different
roles here. In the former quotient the rank test still detects
the classes, by the ideal sequence. In the latter even the
projections are zero.
\end{rem}

\section{Tensoring by an arbitrary action}
\label{sec:auxiliary}

Keep \(G\), \(B\) and the sets \(J_k\) fixed. Let \(D\) be
any separable \(G\)-algebra. In this section \(M[D]=M\tens D\)
always has the diagonal action. Write
\[
 \eta_i:K_i(D^G)\longrightarrow K_i(D)
\]
for the map from the fixed algebra, and put \(E=F\oplus\Sigma F\).
The next result gives the same coefficient \(E\) for all \(D\).

\begin{thm}
\label{thm:tensor}
One has
\begin{equation}
\label{eq:null}
 \Top_*(E[D])=0,\qquad
 K_*(E[D]\rtimes_\nu G)=0
 \quad\text{for every exact functor of Lemma~\ref{lem:cones}}.
\end{equation}
For either value of \(i\), and in each degree \(a=0,1\), there
is a homomorphism
\[
 \Psi_{i,a}:\bigoplus_{k\ge1}K_i(D^G)\longrightarrow
                   K_a(E[D]\rt G)
 \quad\text{with}\quad
 \ker\Psi_{i,a}\subseteq\bigoplus_{k\ge1}\ker\eta_i .
\]
In particular, a class in \(K_i(D^G)\) with image of infinite
order gives a copy of \(\bigoplus_{k\ge1}\Z\) in each target.
\end{thm}

\begin{proof}
\emph{The coefficient extension.}
Tensoring \eqref{eq:double-cone} by \(D\) preserves exactness
before crossing. Indeed \(B=C_0(Y)\), \(I=C_0(O)\) for an
open \(O\subset Y\), and \(Q=C_0(Y\setminus O)\). For
\(D\)-valued functions restriction has the required kernel
and is onto by density of elementary tensors and closed range.
Moreover \(C_f[D]\cong C_{f\otimes\id_D}\). The defining
inclusion stays isometric under spatial tensor product. Lift
the first coordinate by the linear path \((1-t)(f\otimes\id_D)\)
and use \(C_0((0,1),B')[D]=C_0((0,1),B'[D])\) for the remainder,
where \(B'\) denotes the codomain of \(f\). These maps respect
the actions. Thus \(F[D]\) is the second cone for the tensored
extension. Proposition~\ref{prop:local-cone} applies verbatim.
Suspension commutes with all the crossings in question by the
interval calculation, proving \eqref{eq:null}.

\emph{The classes.}
For any \(G\)-algebra \(M\) there is a natural homomorphism
\begin{equation}
\label{eq:fixed}
 M_r\tens D^G\longrightarrow (M[D])_r.
\end{equation}
It is the inclusion obtained by crossing \(M\otimes D^G\)
with the action trivial on the second factor. The regular
representation gives the indicated spatial product, without
an exactness or a K\"unneth hypothesis. Apply this to \(C=C_q\).
For \(v\in K_i(D^G)\) write \(Z_k(v)\) for the image of
\([z_k]\boxtimes v\) in \(K_i((C[D])_r)\).
The arrows in \eqref{eq:loop} for the tensored extension give
\[
 \sum_k Z_k(v_k)\ \longmapsto\
             \ell\Big(\sum_k Z_k(v_k)\Big)
              \in K_{i+1}((F[D])_r).
\]
The map from the finitely supported families \((v_k)\) defines
\(\Psi_{i,i+1}\) by inclusion of the first summand, and
\(\Psi_{i,i}\) by suspending into the second.

\emph{The detector.}
At coordinate \(n\) use the identification
\begin{equation}
\label{eq:untwist}
 (c_0(G)\otimes D)\rt G\simeq\Kc(\ell^2G)\otimes D .
\end{equation}
In fact the change of variables \(f(x)\mapsto\alpha_{x^{-1}}f(x)\)
on \(D\)-valued functions turns the diagonal action into
translation alone. It leaves fixed-algebra entries unchanged.
Under projection to \((B[D])_r\), followed by this coordinate
map and matrix stability, \(Z_k(v)\) therefore gives
\[
                  \one_{J_k}(n)\,\eta_i(v)\in K_i(D).
\]
This uses naturality of the exterior product and the rank-one
projection of \eqref{eq:ranks}; it holds also for nonunital
\(D\) and odd classes. Under the same tests the image from
\(K_i((I[D])_r)\) is finitely supported by \eqref{eq:untwist}
and the direct sum formula. If either \(\Psi_{i,a}\) kills
\((v_k)\), \eqref{eq:loop} places the sum of the \(Z_k(v_k)\)
in that image under the crossed \(j\). Hence
\(\eta_i(v_k)=0\) for every \(k\), as required.
\end{proof}

\subsection{A compact free space}

We first construct a nonempty compact metrizable free
\(G\)-space \(Y\). For each \(s\ne1\) let
\[
 Y_s=\{y\in\{0,1,2\}^G:y(t)\ne y(ts)\text{ for all }t\in G\}.
\]
This is a closed subspace invariant under the left shift. It is
nonempty: the graph with edges \(\{t,ts\}\) has degree at most
two and has no loops. Color successively in an enumeration of
\(G\), each time avoiding the colors of previously colored
neighbors. The product \(Y=\prod_{s\ne1}Y_s\) is compact
metrizable and free. Indeed a fixed point for \(s\ne1\) would
in its \(s\)-coordinate have the same color at \(1\) and \(s\).
The use of right steps in the definition of \(Y_s\) ensures
invariance under the entire left shift.

There is also an invariant probability on \(Y\). For each \(s\)
choose a periodic proper three-coloring on \(\langle s\rangle\):
alternate two colors in even or infinite order, and use the third
at the last vertex in odd finite order. On each coset
\(t\langle s\rangle\) choose a translate uniformly from the finite
orbit of this coloring, independently for distinct cosets. Its
law does not depend on the coset representative. Left translation
permutes the cosets with a change of representative and hence
preserves the product law. Take the product over \(s\).

Let \(\Omega\) be the locally compact spectrum of \(E\) and set
\begin{equation}
\label{eq:free-product}
       Z=\Omega\times Y,\qquad
       X=\Omega^+\times Y,
\end{equation}
where \(\Omega^+\) denotes the one-point compactification.
The space \(\Omega\) is noncompact: \(F\ne0\) by
Proposition~\ref{prop:ghost}, and the spectrum of \(\Sigma F\)
is a nonempty product with the open interval. Separability gives
second countability, so \(X\) is metrizable. Both actions are
free. The measure on \(Y\) gives an invariant probability
on the closed slice \(\{\infty\}\times Y\).

\begin{cor}
\label{cor:free}
For every \(D\) as in Theorem~\ref{thm:tensor}, put
\(D_Y=C(Y)\tens D\) and \(D_X=C(X)\tens D\).
There are decompositions
\begin{align}
\label{eq:split}
 \Top_i(D_X)&=\Top_i(D_Y),\\
 \Ana_i(D_X)&=\Ana_i(D_Y)\oplus\Ana_i(E[D_Y]), \nonumber\\
 \Def_i(D_X)&=\Def_i(D_Y)\oplus\Ana_i(E[D_Y]). \nonumber
\end{align}
Every class coming from an exact completion of \(D_X\) as in
Lemma~\ref{lem:cones} has zero component in the second summand
of the analytic group. If some \(\eta_j\) has an element of
infinite order in its image, that summand contains
\(\bigoplus_{k\ge1}\Z\) in both degrees. In particular this
holds whenever \(D\) is unital and \([1_D]\) has infinite order.
\end{cor}

\begin{proof}
The restriction to the closed slice in \eqref{eq:free-product}
has an equivariant section given by functions independent of
the first variable. The kernel is \(E[D_Y]=C_0(Z)\tens D\).
This extension remains split after reduced crossing: from
polynomials approximating a kernel element subtract the section
of their quotients. The remainders lie in the crossed ideal and
converge to the given element. Both functors thus split, and
assembly is diagonal by naturality. Now apply \eqref{eq:null}
to \(D_Y\). For \(\nu\) the split analytic ideal has zero
\(K\)-groups, so its comparison to reduction has the asserted
zero component.

A fixed class of \(D\) maps to a fixed class for \(D_Y\)
by constant functions. Its image in \(K_*(D_Y)\) retains its
order, since evaluation at any point of \(Y\) is a left inverse
at the level of ordinary algebras. This evaluation need not be
equivariant. Apply Theorem~\ref{thm:tensor} to \(D_Y\).
\end{proof}

For \(D=\C\) this gives the commutative coefficient \(C(X)\).
More generally it applies to every unital \(D\) admitting a
tracial state, even if the state is not invariant: the ordinary
trace pairing takes its unit to \(1\). For any nonempty compact
metrizable \(G\)-space \(W\), one may in particular take
\(D=C(W)\). The conclusion concerns the diagonal action on
\(X\times W\), and holds with the \emph{same} \(X\) for
all these actions. In contrast, for the translation coefficient
\(C_0(G)\), the point-mass cut-off on the free orbit gives a
rank-one projection generating \(K_0(\Kc(\ell^2G))\); the odd
target is zero. In fact this coefficient is proper.

\part{The group}
\label{part:graphs}

\section{Expanding graphs of large girth}
\label{sec:finite-graphs}

We give the details of the graph input to the construction. The
argument is taken from \cite{Simultaneous}. We only
need a sequence of graphs and an injection on each vertex set.
The order estimate will give a single alphabet for all the graphs.

\begin{prop}
\label{prop:finite-graphs}
For every sufficiently large integer \(n\) there is a connected
simple \(6\)-regular graph on \(n\) vertices, of girth \(\sigma\),
such that
\begin{equation}
\label{eq:expander-input}
 n\le 6^{2\sigma},\qquad
 6I-\Adj\ge\frac1{120{,}000}I
 \quad\text{off the constants}.
\end{equation}
For any vertex set \(B\), its unoriented edge boundary satisfies
\(\abs{\partial B}\ge\frac1{100}\min(\abs B,n-\abs B)\).
\end{prop}

\subsection{Conditioning permutations}

Let \(\pi_1,\pi_2,\pi_3\) be independent uniform permutations of
\(\{1,\ldots,n\}\). A prescription \(A\) fixes, for each color
\(j\), a partial injection \(\pi_j(x)=y\). Write \(V(A)\) for
the union of all the sources and targets. For a finite indexed
family \((E_i)\) of prescriptions let \(N(A)\) consist of those
indices for which \(V(E_i)\) meets \(V(A)\). Write
\(N_i=N(E_i)\setminus\{i\}\) and \(D_J=\bigcap_{j\in J} E_j^c\).

\begin{lem}
\label{lem:conditioning}
Suppose \(0<x_i<1\) and
\(\Pr(E_i)\le x_i\prod_{j\in N_i}(1-x_j)\).
Then \(D_J\) has positive probability for every \(J\), and every
prescription \(A\) satisfies
\begin{equation}
\label{eq:inflation}
 \Pr(A\mid D_J)
 \le \Pr(A)\prod_{j\in J\cap N(A)}(1-x_j)^{-1}.
\end{equation}
\end{lem}

\begin{proof}
First let \(J\cap N(A)=\varnothing\). Starting from the original
permutations, force the arrows of \(A\) successively. To force
\(\pi_i(x)=y\), interchange the images of \(x\) and
\(\pi_i^{-1}(y)\). This preserves the previously forced arrows.
If \(r\) arrows of color \(i\) were already fixed, each permutation
satisfying the additional arrow has exactly \(n-r\) preimages:
one can interchange its value at \(x\) with the value at any
as yet unfixed source, including \(x\) itself. The output law is
therefore the uniform conditional law given \(A\).

Moreover, forcing \(A\) preserves every event \(E_j\), \(j\in J\),
that was true before the operation. The source \(x\) of the
exchange is disjoint from that prescription. If the other exchanged
source belonged to it in color \(i\), then its target \(y\) would
belong to it as well. Thus the occurrence of any of these events
persists. In particular,
\begin{equation}
\label{eq:disjoint-test}
 \Pr(D_J\mid A)\le\Pr(D_J),\qquad
 \Pr(A\mid D_J)\le\Pr(A)
\end{equation}
whenever the second conditional probability is defined.

We prove by induction on \(\abs J\) both positivity of
\(\Pr(D_J)\) and \(\Pr(E_i\mid D_J)\le x_i\) for \(i\notin J\).
The latter bound for smaller sets gives positivity by removing
one index. Split \(J=U\sqcup W\) with \(W=J\cap N_i\).
By \eqref{eq:disjoint-test} and the chain rule,
\[
 \Pr(E_i\mid D_J)
 \le \frac{\Pr(E_i\mid D_U)}{\Pr(D_W\mid D_U)}
 \le \Pr(E_i)\prod_{j\in W}(1-x_j)^{-1}\le x_i.
\]
Each factor in the lower bound on the denominator conditions on
strictly fewer than \(\abs J\) avoidances, unless \(W\) is empty,
when the denominator is one. The empty initial set gives the
induction base. The same calculation with \(A\) in place of
\(E_i\), now using all the conditional bounds just proved, gives
\eqref{eq:inflation}.
\end{proof}

\subsection{Girth and expansion on the same graph}

\begin{proof}[Proof of Proposition~\ref{prop:finite-graphs}]
Each pair \((j,x)\) supplies one undirected edge occurrence
between \(x\) and \(\pi_j(x)\). A loop counts twice in the degree,
so this multigraph is \(6\)-regular. Set
\(g=\lceil\frac12\log_6 n\rceil\), and take \(n\) large enough
that \(3\le g<n/2\).

\emph{Short cycles.}
For each \(1\le\ell<g\), list \(\ell\) distinct vertices in
cyclic order and choose a signed color for each step. A positive
step \(x\to y\) of color \(j\) prescribes \(\pi_j(x)=y\);
a negative step prescribes \(\pi_j(y)=x\). Keep just the consistent
prescriptions with \(\ell\) distinct edge occurrences. This includes
loops and all parallel pairs, including a transposition of a single
color, but excludes using the same occurrence twice. Every short
cycle thus gives an event to exclude. Repeated descriptions are
harmless.

The probability of such a prescription is
\(\prod_{j=1}^3(n)_{\ell_j}^{-1}\le(n-g)^{-\ell}\), where
\((n)_s=n(n-1)\cdots(n-s+1)\) and \(\ell_j\) counts its arrows
of color \(j\). Give it weight \(2(n-g)^{-\ell}\).
At most \(\ell6^\ell n^{\ell-1}\) descriptions of length \(\ell\)
use any given vertex. Hence the sum of the weights incident to a
vertex is bounded by
\[
 \delta_n=\frac2n\sum_{\ell<g,\ \ell\ge1}
     \ell6^\ell\left(\frac{n}{n-g}\right)^\ell
 \le\frac{4g6^g}{5n}\le\frac{24g}{5\sqrt n}
\]
for large \(n\), since \(\exp(2g^2/n)\le2\) eventually.
All weights are then at most \(1/2\). Since \(g\delta_n\to0\),
the product over neighbors of \(1-x_j\) is at least
\(\exp(-2g\delta_n)\ge1/2\). Lemma~\ref{lem:conditioning}
shows that the event \(D\) excluding all these cycles has positive
probability. On \(D\) the graph is simple and has girth at least
\(g\). In addition, for every test prescription \(A\),
\begin{equation}
\label{eq:vertex-charge}
 \Pr(A\mid D)\le e^{2\abs{V(A)}\delta_n}\Pr(A).
\end{equation}

\emph{Cuts.}
Let \(\abs B=k\le n/2\), \(k\ge1\). Each permutation has just as
many arrows leaving \(B\) as entering \(B\). If
\(\abs{\partial B}\le k/100\), at most \(r=\lfloor k/200\rfloor\)
of the \(3k\) arrows based in \(B\) leave it. Fix \(3k-r\) slots
which must have target in \(B\), say \(s_j\) slots in color \(j\).
Their internal-image event is a disjoint union over injections
into \(B\) in each color. All these prescriptions have vertex
set contained in \(B\). Summing \eqref{eq:vertex-charge} over
them costs a factor of at most \(e^{2k\delta_n}\), whereas their
total probability before conditioning is
\[
 \prod_{j=1}^3\frac{(k)_{s_j}}{(n)_{s_j}}\le(k/n)^{3k-r}.
\]
Taking a union over the sets and the omitted slots, the probability
conditional on \(D\) of any such cut at size \(k\) is bounded by
\begin{align}
\label{eq:smallcut}
 \binom nk\binom{3k}{r}e^{2k\delta_n}(k/n)^{3k-r}
 &\le \left[e^{53/50}(k/n)^{399/200}\right]^k .
\end{align}
Indeed, \(\binom nk\le(en/k)^k\) and
\(\binom{3k}{r}\le(600e)^{k/200}\le e^{k/25}\) by monotonicity
of \(x\log(3ke/x)\) for \(0<x\le3k\), with the case \(r=0\)
immediate. We took \(\delta_n\le1/100\).

For \(k\le\sqrt n\) the bracket in \eqref{eq:smallcut} is at
most \(e^{53/50}n^{-399/400}\). For \(k>\sqrt n\) it is at most
\(e^{53/50}2^{-399/200}<1\). The two geometric sums tend to
zero. Hence for every sufficiently large \(n\) there is a graph
satisfying both the girth and the cut requirements. The cut bound
implies connectedness.

\emph{The off-constants estimate.}
For \(z\ge0\) supported on at most \(n/2\) vertices, integrate the
cut estimate on the sets \(\{z^2>t\}\) over \(t\ge0\).
Cauchy--Schwarz gives, with each edge counted once,
\[
 \frac1{100}\norm z_2^2
 \le\sum_{xy}\abs{z(x)^2-z(y)^2}
 \le\left(\sum_{xy}\abs{z(x)-z(y)}^2\right)^{1/2}\sqrt{12}\,\norm z_2.
\]
For real mean-zero \(f\), subtract a median \(a\) and apply this
bound to the positive and negative parts separately. Their edge
differences have opposite signs or vanish, so the energy of \(f\)
dominates the sum of their energies. Their squared norms sum to
\(\norm{f-a}_2^2=\norm f_2^2+na^2\). Squaring the displayed
inequality after division for nonzero \(z\) proves the claimed
gap. Apply the real estimate to the real and imaginary parts for
complex functions.
\end{proof}

\section{A finite set of labels}
\label{sec:labelling}

Choose the graphs \(\Theta_i\) of Proposition~\ref{prop:finite-graphs}
with strictly increasing orders \(n_i\to\infty\). Their girths
\(\sigma_i\) tend to infinity. Fix
\[
 M=100,\qquad \lambda=1/M,\qquad h_i=\lfloor\lambda\sigma_i\rfloor .
\]
After passing to a subsequence assume that \(\lambda\sigma_i>3\)
and that the \(h_i\) are strictly increasing. Number the vertices
of each graph from \(1\) to \(n_i\).

\subsection{Words across the family}

An oriented path is simple if its vertices are distinct and immersed
if it has no immediate retracing. Write \(S^{\pm1}\) for a finite
alphabet \(S\) together with its formal inverses. Reversal of an edge
inverts its label. A labelling is reduced if the outgoing edges at any
vertex have distinct labels.

\begin{defn}
\label{def:long-paths}
A reduced labelling of the disjoint union of the graphs has the
\emph{long path property} at scale \(\lambda\) if the word on a simple
path of length at least \(\lambda\sigma_i\) in \(\Theta_i\) labels no
other oriented simple path in the union.
\end{defn}

The following argument for sparse families follows \cite[\S3]{Yu26}.
The two issues are coincidences in different graphs and coincidences
between intersecting paths in the same graph. We separate them by using
different coordinates of the alphabet. For background on small
cancellation labellings see \cite{Osa20}.

\begin{lem}[Finite local lemma]
\label{lem:local}
Let each event \(E\) in a finite family be independent of the
collection of events outside \(\{E\}\cup N_E\), where \(N_E\)
is a set of other events. If \(0<x_E<1\) and
\[
 \Pr(E)\le x_E\prod_{J\in N_E}(1-x_J)
\]
for every \(E\), then the probability of avoiding all events is positive.
\end{lem}

\begin{proof}
Induct on the size of a set \(U\) of other events to bound
\(\Pr(E\mid\bigcap_{J\in U}J^c)\) by \(x_E\). The induction
hypothesis and the chain rule first give positivity of the
conditioning event. Condition on the complements of the
non-neighbors in \(U\). Independence gives \(\Pr(E)\) before
the remaining conditioning. If \(U\cap N_E\ne\varnothing\), the
numerator in that further conditional probability is bounded by
\(\Pr(E)\), and the denominator is at least
\(\prod_{J\in U\cap N_E}(1-x_J)\) by the chain rule and induction.
This gives the required bound, including the case of no neighbors.
A final use of the chain rule gives the lower bound
\(\prod_E(1-x_E)>0\).
\end{proof}

\begin{prop}
\label{prop:labelling}
This family admits a reduced labelling
with the long path property. One may take
\begin{equation}
\label{eq:alphabet}
 \begin{split}
 C&=6^{4M+1},\qquad L=256C,\qquad J=C^6,\\
 S&=\{1,\ldots,L\}\times\{1,\ldots,11\}\times\{1,\ldots,J\}.
 \end{split}
\end{equation}
\end{prop}

\begin{proof}
Orient each edge from the smaller to the larger numbered vertex.
Use a positive letter in that orientation. For \(h=h_i\), the
number of oriented simple paths of length \(h\) in \(\Theta_i\)
is at most
\[
 n_i6^h\le C^h,
 \qquad \sigma_i<M(h+1)\le 2Mh.
\]

\emph{Different graphs.}
Having chosen the first coordinates on the earlier graphs, choose
independent uniform first coordinates on the unoriented edges of the
next graph. For each earlier \(j\) and each simple path of length
\(h_j\) in the new graph, forbid its unsigned first-coordinate word
from matching any such word in \(\Theta_j\). Its edges are distinct,
so the probability of this event is at most
\((C/L)^{h_j}=256^{-h_j}\).

A path of length \(h\) shares an edge with at most
\(2h h_j6^{h_j-1}\le h h_j12^{h_j}\) oriented paths of length
\(h_j\), by specifying a common edge, its position and direction and
then extending both ways. Events on edge-disjoint paths use disjoint
variables. Give an event of length \(h\) weight \(48^{-h}\). Since
the earlier lengths are distinct, the sum of the neighboring weights
is at most
\[
 h\sum_{j}h_j(12/48)^{h_j}
 \le h\sum_{\ell\ge1}\ell\,4^{-\ell}=4h/9.
\]
The inequality \(\log(1-x)\ge-2x\) for \(0\le x\le1/2\)
bounds the product in Lemma~\ref{lem:local}, including the factor
\(48^{-h}\), from below by \(48^{-h}e^{-8h/9}>256^{-h}\).
Thus a first-coordinate coloring exists at each stage.

\emph{One graph.}
The second coordinate is a proper edge coloring, obtained greedily
since an edge meets at most ten others. Give the edges independent
uniform third coordinates. Suppose two different simple paths of
length \(h_i\) have the same signed second-coordinate word. They
cannot use the same edge at the same position. Opposite traversals
would give opposite signs, while a common directed edge at that
position determines the two paths forwards and backwards by
reducedness.

The equalities required of the third coordinates form a loopless
multigraph on the unoriented edges used, with \(h_i\) requirements
and degree at most two. Indeed, each edge occurs at most once on
each path. A component on \(v\ge2\) vertices with \(e\) requirements
contributes probability \(J^{-(v-1)}\), and \(e\le v\le2(v-1)\),
including a double edge. Distinct components use disjoint variables.
The union bound over the ordered pairs of paths is at most
\[
 C^{2h_i}J^{-h_i/2}=C^{-h_i}<1.
\]
Choose the first successful coloring in lexicographic order at each
step, ordering the edges by their endpoints. Equal words in two
graphs would agree in the unsigned first coordinate on the prefix
of the earlier length. In a single graph the length-\(h_i\) prefix
identifies the path, and the continuation is forced by reducedness.
This proves the assertion.
\end{proof}

\section{A group containing the vertex sets}
\label{sec:diagrams}

The following argument applies for \(0<\lambda<1/24\) with
\(\lambda\sigma_i>3\). Only Proposition~\ref{prop:injection}
will be needed. We use a plane diagram so that a possible
collision of vertices can be compared with a smaller one.

\subsection{The exterior lift}

Let
\begin{equation}
\label{eq:presentation}
 \Gamma=\langle S\mid \text{labels of closed walks in the }\Theta_i\rangle,
 \qquad X=\Cay(\Gamma,S).
\end{equation}
Initially \(X\) is the formal labelled Cayley graph: from each \(g\)
there is a directed edge to \(gs\) for each positive generator \(s\)
and the reverse traversal has label \(s^{-1}\). We have not yet
excluded loops or parallel edges. Fix the vertex numbered \(1\) in
each \(\Theta_i\). Reading a path from this vertex defines
\(\phi_i:\Theta_i\to X\), since the concatenation of one choice
with the reverse of another gives a relator.

A plane diagram is a finite connected plane graph. We read the
contour of each face with its incidences; a contour may repeat
vertices and edges. We use the edge-path form of van Kampen's lemma.
The exterior word is freely equal to a product of conjugates of the
oriented bounded-face words, one per face. Conversely such a product
gives a diagram with at most that many faces, with the prescribed
based exterior word. One may fold inverse edges and insert boundary
spurs. There is also a version for walks with specified target
vertices, using actual directed edges and their reverses as letters.
Throughout we distinguish a position on a contour from the vertex
visited at that position.

\begin{prop}[Vertex separation]
\label{prop:injection}
Each \(\phi_i\) is injective on vertices.
\end{prop}

\begin{proof}
Suppose \(u\ne v\) have the same image. A path from \(u\) to \(v\)
has null word in \(\Gamma\). Choose a plane diagram for that
word and mark the position where the exterior reading starts and
ends. Record the actual lift of the exterior as a linear walk from
\(u\) to \(v\), and separately a closed source lift of each bounded
contour. The face relations give a consistent group evaluation
of diagram vertices. Two visits to the same group vertex need not
yet give the same source vertex.

Among all such diagrams, varying the pair, path and source graph,
minimize first the number \(F\) of bounded faces and then the
number \(E\) of edges. We describe the reductions in some detail,
since one of them uses the minimum over \emph{all} the source graphs.

\medskip
\emph{Short contours and mergers.}
No bounded face has freely trivial word. Otherwise we could omit
its conjugate in the contour identity and rebuild a diagram with
fewer faces and the same based exterior word and exterior lift.
A closed source walk shorter than its girth reduces to the empty
walk by retracings: a nonempty reduced closed walk contains a simple
cycle. Hence each face has perimeter at least its source girth.

Compare the two occurrences of a shared edge in the same physical
direction in the diagram. We say that their lifts agree when they
give the same directed edge in the disjoint union of the sources.
If distinct bounded faces agree there, delete the edge. It is a
nonbridge, so the graph stays connected, even for a loop edge.
The two faces merge, and splicing the remainders of their contours
gives a closed source lift. Repeated vertices or other shared edges
are allowed on the new contour. This decreases \(F\). If one
occurrence is exterior, replace just that occurrence by the
complementary face walk. Agreement preserves the endpoints of the
linear exterior lift, also when the occurrence is first or last.
Again \(F\) decreases.

\medskip
\emph{Leaves and bridges.}
At an unmarked leaf the unique contour entering the leaf retraces
the incident edge. Reducedness forces the same retracing on its
lift. Removing the leaf preserves the lifts and decreases \(E\).

Suppose a bridge \(e\) occurs twice on a bounded face \(D\).
Deleting its open edge gives an exterior component \(K\) and a
component \(J\) reached by the excursion \(e\gamma\bar e\) on
\(D\). Here \(\gamma\) is the exterior contour of \(J\), possibly
empty if \(J\) is a point. Indeed, following the contour from the
first crossing into \(J\) to the crossing back traces exactly this
walk. Deleting the bridge closes the two portions of the contour
separately and leaves the other contour cycles unchanged. In
particular the original exterior contour in \(K\) persists. The
corner at which the bridge was attached belongs to a different,
bounded region of \(K\). Thus \(F(K)\ge1\), and Euler's formula
gives \(F(K)+F(J)=F\).

The endpoints of the \emph{lift} of \(\gamma\) in the source of
\(D\) have equal group image by the diagram \(J\). If the lifted
endpoints were distinct, \(J\) would exhibit a collision with
\(F(J)<F\), contrary to the global minimum. With the endpoints
equal, reducedness identifies the lifted bridge traversals as
inverses. We may therefore omit \(e\gamma\bar e\) from \(D\),
retaining a closed lift on the shortened face of \(K\). This
preserves the exterior and decreases \((F,E)\) lexicographically.

\medskip
\emph{Arcs.}
Suppress the unmarked bivalent vertices, calling the resulting
chains arcs. A loop arc is allowed. Connectedness and the mark
exclude a wholly suppressed circle. On either side of an arc the
contour lift is continuous through its interior vertices. An arc
incident to a bounded face has a different contour on the opposite
side, since a single face on both sides of an edge would make that
edge a bridge. The two lifts disagree on every edge by the merger
argument.

An arc of length greater than two has freely reduced linear word.
Otherwise, a cancelling pair has an unmarked bivalent middle and
three distinct vertices, even on a loop arc, where only the two
ends of the full chain can coincide. Contract the two-edge tree
in the plane. The outer vertices have the same group value, which
we give to the contracted vertex; no other edge met the middle.
Every lifted occurrence of the pair retraces by reducedness.
Thus the contraction preserves all lifts, keeps \(F\) fixed and
lowers \(E\) by two.

Let the source girths on the two sides of a bounded-face arc be
\(\sigma,\sigma'\). If its length were at least
\(\lambda\min(\sigma,\sigma')\), take a prefix of length
\(\lceil\lambda\min(\sigma,\sigma')\rceil\). The arc has length
greater than two, so both lifted prefixes are immersed. The prefix
length is strictly less than either girth, and consequently both
prefixes are simple. In the smaller-girth graph the prefix reaches
the uniqueness threshold. Definition~\ref{def:long-paths} then
identifies the lifted edges already at the first position, a
contradiction. Shortness relative to both girths has thus been
established without using injectivity.

\medskip
\emph{Counting.}
Write \(b\) and \(v_D\) for the numbers of arcs and vertices after
suppression. With at most \(m\) marked vertices, Euler's identity
and the sum of valences give
\[
 v_D-b+F=1,\qquad 2b\ge3(v_D-m),\qquad b\le3F+3m-3.
\]
These inequalities include the isolated marked vertex. A face of
source girth \(\sigma\) has perimeter at least \(\sigma\) and all
its incident arcs have length less than \(\lambda\sigma\).
Counting incidences with multiplicity gives \(F/\lambda\le2b\), so
\begin{equation}
\label{eq:diagram}
 (1/\lambda-6)F\le 6m-6.
\end{equation}
There is just one mark here. Thus \(F=0\), and the exterior word
of the resulting tree freely cancels. Each free cancellation lifts
to a retracing by reducedness. The lifted path closes, contradicting
\(u\ne v\).
\end{proof}

\begin{cor}
\label{cor:placement}
The finitely generated group \(\Gamma\) admits the placements of
Definition~\ref{def:placement}.
\end{cor}

\begin{proof}
Place \(v\in\Theta_i\) at \(\phi_i(v)^{-1}\). If the oriented
edge from \(v\) to \(v'\) has label \(a\), then
\(\phi_i(v')^{-1}=a^{-1}\phi_i(v)^{-1}\).
Take the images of the signed alphabet in \(\Gamma\) as steps,
omitting the identity. Proposition~\ref{prop:injection} ensures
no edge collapses, and Proposition~\ref{prop:finite-graphs}
gives the common spectral bound.
\end{proof}

\section{Integral cycles and torsion}
\label{sec:cycles}

Retain the formal edges of \(X\) in \eqref{eq:presentation}.
In this section \(Z_1\) denotes integral cellular cycles of finite
support. For \(c=(g,i)\) write \(j_c=g\phi_i\).
The maps are injective on vertices and identify the source
edges with actual edges of \(X\) by reducedness. We do not
identify indices even if we have not yet distinguished their images.

\begin{prop}
\label{prop:resolution}
The \(\Z\Gamma\)-linear map
\begin{equation}
\label{eq:cyclemap}
 J:\mathcal A=\bigoplus_{c=(g,i)} Z_1(\Theta_i)
       \longrightarrow Z_1(X),\qquad
 (v_c)\longmapsto\sum_c(j_c)_*v_c
\end{equation}
is an isomorphism. The group \(\Gamma\) is torsion-free and has
integral cohomological dimension two.
\end{prop}

\begin{proof}
\emph{Generation.}
As a covering of the rose with edge set \(S\), the graph \(X\)
has fundamental group \(\ker(F(S)\to\Gamma)\), based at \(1\).
By the presentation this is generated as a group by based loops
consisting of a stem, a closed walk in some \(j_c(\Theta_i)\)
and the reverse stem. Indeed, if the word conjugating a relator
ends at \(h\) and the relator starts at vertex \(v\) of its
source, choose \(g=h\phi_i(v)^{-1}\). Abelianization of a graph
fundamental group is its integral cycle group, proving surjectivity.

\emph{From a relation to a sphere.}
Suppose \(0\ne v\in\ker J\). Represent its coordinates by
oriented closed walks, and choose stems to obtain a product
of based loops. Its abelianization is zero. Write its inverse
as a product of commutators in \(\pi_1(X,1)\). In each commutator
expand both factors using the preceding generators, using the
exact inverse expansions with the same indices for their inverses.
Appending these commutators adds zero in each summand of
\(\mathcal A\). The corrected product is trivial in \(\pi_1(X,1)\)
and still has vector \(v\).

We need a sphere diagram which accounts for every assigned walk,
including multiplicities. Omit empty walks. Map a punctured sphere
into \(X\) with the walks on its boundary circles, read with the
orientations of the missing disks. For this, place holes in a
disk and cut along disjoint spokes from a common outer basepoint
to the holes, ordering them by the product above. Map the outer
boundary to \(1\) and the spokes to the stems. The resulting
polygon has null boundary word by the product identity and can
be filled in \(X\) by edge retracings. Reglue the spokes and
cap the constant outer circle. This is a piecewise linear map
into a finite subgraph.

Choose a point in the interior of each used edge of \(X\),
avoiding the images of all subdivision vertices in a triangulation
on which the map is piecewise linear. The inverse images are
disjoint arcs and circles: in each triangle mapping into an
edge a nonempty level is a segment, and endpoints match across
interior sides. Each original boundary step meets one level
once. An arc pairs steps on the same actual edge with opposite
orientations, by its transverse coordinate in that edge.
Ignore the closed levels.

Restore the missing disks and join the paired positions by narrow
disjoint strips along the arcs. Each connected component of
the disks and strips is planar since it lies in the sphere.
Cap every boundary circle separately. On each resulting sphere
take one vertex in each cap and an edge for each strip, running
from a cap center to the middle of a long side, across the strip
and to the center on the other side. Use disjoint radii in each
cap. The faces are the original disks with adjoining half-strips
and sectors, one face per occurrence. The corners around a cap
map to one vertex of \(X\), since the two paired steps have
opposite directions. This constructs a graph map with the
prescribed face walks, also when the two positions are on one
disk or an edge is a loop. The sums of oriented lifted face
chains, each in its assigned coordinate, add over these spheres
to \(v\). At least one sphere has a nonzero vector.

\emph{Spherical reductions.}
Among connected sphere diagrams with graph map to \(X\), assigned
closed lifts on all faces and nonzero vector, minimize the pair
\((F,E)\) of the number of faces and the number of edges.
A graph consisting of a point has zero vector.

No contour is freely trivial. To see this, remove a small disk
inside each face and map the remaining collars to their contours
by radial retraction in each characteristic disk. This also
works for repeated boundary incidences. If a contour is freely
trivial, fill its hole in \(X\). Each retracing lifts to a
retracing, so the omitted face contributes zero. Reapply the
strip construction to the remaining holes to obtain a nonzero
component with fewer faces. Thus every contour has length at
least the girth of its source.

If an edge separates different faces with the same assignment
\(c\), delete it and splice their contours, preserving the vector:
the two incidences cancel in the same copy. Conversely, agreement
of the two lifts as directed source edges, read in the same
physical direction, forces the indices to agree. Indeed they
have the same source index and initial vertex \(u\) and then
\(g\phi_i(u)=g'\phi_i(u)\) gives \(g=g'\).

A bridge has two occurrences on one face, with contour of the
form \(e\,u\,\bar e\,w\). Delete its open edge and take the
two components with their induced rotation orders on separate
spheres. The new face contours are \(u,w\), possibly constant;
all other contours persist. The ends of \(u\) have the same
target vertex, hence the same lift by
Proposition~\ref{prop:injection}. The bridge steps thus cancel
in their assigned coordinate, and both new faces inherit
closed lifts. Their two diagram vectors add to the old vector.
There are \(F+1\) faces in total and at least one in each
component. Each has at most \(F\) faces and strictly fewer
edges, contradicting minimality on a nonzero component.

Suppress bivalent vertices, retaining one mark if the entire
graph is a circle. Each arc has two different incident faces.
An arc of length greater than two has reduced linear word:
contracting an internal inverse pair contracts a two-edge tree
as in Proposition~\ref{prop:injection}. It preserves the face
set and all lifted chains, but lowers \(E\). For source girths
\(\sigma,\sigma'\), an arc reaching
\(\lambda\min(\sigma,\sigma')\) would therefore have a prefix
of length \(\lceil\lambda\min(\sigma,\sigma')\rceil\) simple
on both lifts. The long path property identifies the directed
lifts, contrary to the face merger. This works also with the
one marked circle.

If \(b,t\) count arcs and retained vertices,
\[
 t-b+F=2,\qquad 2b\ge3(t-1),\qquad b\le3F-3 .
\]
But each face has more than \(1/\lambda=100\) incident arcs,
counted with multiplicity. This contradicts \(2b\le6F-6\)
and proves injectivity.

\emph{The resolution.}
Write \(R=\Z\Gamma\). Translation of the index \(g\) makes
\(\mathcal A=R\otimes_{\Z}\bigoplus_i Z_1(\Theta_i)\) free
over \(R\). The augmented chain sequence of the connected
graph now gives a free resolution
\begin{equation}
\label{eq:resolution}
 0\longrightarrow\mathcal A\xrightarrow{J}R^{(S)}
  \xrightarrow{\partial} R\xrightarrow{\epsilon}\Z
  \longrightarrow0,\qquad \partial(e_s)=s-1.
\end{equation}
Any nontrivial torsion would give a subgroup \(C_p\) of prime
order. Restriction to it preserves freeness by the coset
decomposition. But for \(C_p=\langle w\rangle\) the periodic
resolution alternates \(w-1\) and \(1+w+\cdots+w^{p-1}\).
Exactness follows by comparing coefficients and taking their
sum. Applying \(\Hom_{\Z C_p}(-,\Z)\) gives
\(H^4(C_p;\Z)=\Z/p\), impossible for a resolution of length two.

Finally, taking coinvariants in \eqref{eq:resolution} gives
\(H_2(\Gamma;\Z)\) as the kernel of a map from
\(\bigoplus_i Z_1(\Theta_i)\) to \(\Z^{(S)}\). Each summand
has rank \(2n_i+1\), while \(S\) is finite. The kernel has
infinite rank, so the cohomological dimension is exactly two.
\end{proof}

\section{Two generators and an integral character}
\label{sec:embedding}

The placements are unchanged on passing to a countable overgroup.
We use this freedom to retain an integral character, needed in
Part~\ref{part:scalar}. The construction is a variant of the
embedding method of \cite{HNN49}. We recall that a group is
\(C^*\)-simple if its reduced group \(C^*\)-algebra is simple.

\begin{prop}
\label{prop:embedding}
Let \(K\ne1\) be countable and \(h_K:K\to\Z\) a homomorphism.
There is an embedding of \(K\) in a two-generated
\(C^*\)-simple group \(G\) such that \(C_r^*G\) has a unique
tracial state and \(h_K\) extends to an epimorphism \(h:G\to\Z\).
If \(K\) is torsion-free, so is \(G\). If \(K\) has integral
cohomological dimension two, so does \(G\).
\end{prop}

\begin{proof}
\emph{The two free bases.}
Put \(B=K*F(a,b)\) and extend the given homomorphism to \(B\)
by \(h(a)=h(b)=1\). Choose generators \(k_i\), \(i\ge1\),
of \(K\) with \(h_K(k_i)\le0\), inverting individual generators
as needed and allowing repetitions.
Set \(m_i=1-h_K(k_i)\ge1\) and
\[
 u_i=a^iba^{-i}\ (i\ge0),\qquad v_0=a,\qquad
 v_i=k_i b^ia^{m_i}b^{-i}\ (i\ge1).
\]
The \(u_i\) freely generate their subgroup \(U\): in a reduced
block word the intervening powers of \(a\) have nonzero
exponents given by successive differences of indices.
Retracting \(B\) to \(F(a,b)\) sends the \(v_i\) to
\(b^ia^{m_i}b^{-i}\), with \(m_0=1\). The same calculation
with \(a,b\) interchanged proves that the \(v_i\) freely
generate their subgroup \(V\).

Form the HNN extension \(G=\langle B,t\mid tu_it^{-1}=v_i,\
i\ge0\rangle\). By the normal form theorem \(B\) embeds.
Every \(u_i,v_i\) has \(h\)-value one, so we may set \(h(t)=0\).
Now \(a=tbt^{-1}\) and
\[
        k_i=(ta^iba^{-i}t^{-1})b^ia^{-m_i}b^{-i}.
\]
Thus \(b,t\) generate \(G\).

\emph{Half-trees.}
Use the Bass--Serre tree \cite{Serre80} with vertices \(G/B\)
and positive edges \(gU:gB\to gt^{-1}B\).
There is no inversion. If \(K\) is torsion-free then \(B\)
is torsion-free by the free product normal form. A finite-order
element of \(G\) fixes a vertex, by taking the center of the
finite subtree spanned by an orbit. Thus it belongs to a
conjugate of \(B\), proving the torsion assertion.

At \(B\) the two edge directions are indexed by \(B/U\)
and \(B/V\). Both indices are infinite: use \(a^j U\) and
\(b^j V\), since the respective exponent homomorphisms,
zero on \(K\), vanish on \(U,V\). For \(1\ne w\in K\)
the outgoing edges \(U,wU\) have stabilizers intersecting
trivially by the free product normal form, since
\(U\subset F(a,b)\). A translate of
this pair occurs at every vertex.

For a directed edge \(e\) let \(R(e)\) be the vertex set on
its terminal side after removing the edge. No \(s\ne1\)
can fix \(R(e)\) pointwise: it contains a vertex together
with every neighbor and hence the preceding pair. Choose
\(x\in R(e)\) moved by \(s\). At \(x\) exclude the directions
to the complement, to \(sx\), and the pullback by \(s\)
of the direction at \(sx\) toward \(x\). Any remaining edge
points into a smaller half-tree whose translate by \(s\)
is disjoint from it, since they branch away from opposite
ends of \([x,sx]\). Iterating for a finite
\(S\subset G\setminus\{1\}\) gives a single \(R\) disjoint
from all \(sR\), \(s\in S\). Its complement is the half-tree
for the reverse edge. At any vertex choose \(n\) distinct
edges pointing away from it of this same orientation type.
Transitivity on that type gives \(g_1,\ldots,g_n\) with
the \(g_jR^c\) disjoint.

For a group \(L\) acting without inversion on a tree, its
augmented cellular sequence has the form
\[
 0\longrightarrow\bigoplus_e\Z[L/L_e]\longrightarrow
 \bigoplus_v\Z[L/L_v]\longrightarrow\Z\longrightarrow0,
\]
over edge and vertex orbit representatives. A resolution
over a stabilizer induces a resolution of its permutation module
of the same length since \(\Z L\) is free over that subgroup
ring. The projective dimension of \(\Z\) is consequently bounded
by the maximum of the vertex dimensions and one plus the edge
dimensions, by the long exact sequence of \(\operatorname{Ext}\).
Apply this first to the free product \(B\), then to \(G\),
whose edge group is free. Free groups have dimension at most
one by their Cayley trees. If \(K\) has dimension two the upper
bound is two, and restriction of projective resolutions to \(K\)
gives the opposite bound.

\emph{Averaging.}
Let \(x\in\C[G]\) have zero regular trace, and take \(S\)
to be its support. Pull \(R\) back to a set \(A\subset G\)
by \(g\mapsto gB\). Then compression of \(x\) to \(\ell^2 A\)
is zero. For \(x_j=\lambda_{g_j}x\lambda_{g_j}^*\), write
\(Q_j\) for the projection onto \(\ell^2(g_jA^c)\). We have
\[
 x_j=Q_jx_j+(1-Q_j)x_jQ_j,\qquad
 \left\|\frac1n\sum_{j=1}^n x_j\right\|
              \le\frac{2}{\sqrt n}\norm{x}.
\]
Indeed the first summands have orthogonal ranges and so do
the adjoints of the second summands. Each sum has norm at most
\(\sqrt n\norm{x}\) by applying it to a vector.

Trace-zero polynomials are dense in the trace-zero subspace,
by subtracting the trace from a polynomial approximation.
Therefore \(\tau_G(y)1\) belongs to the closed convex hull of
the group conjugates of every \(y\in C_r^*G\). Every tracial
state agrees with \(\tau_G\) on \(y\). Also any nonzero closed
ideal contains a nonzero positive \(y\), and hence the scalar
\(\tau_G(y)1\). This scalar is nonzero since
\(\tau_G(y)=\norm{y^{1/2}\delta_1}^2\) and \(y^{1/2}\)
commutes with the right translations. Thus the ideal is all
of \(C_r^*G\).
\end{proof}

\begin{rem}
\label{rem:cosets}
For any \(L\le G\), restriction of the regular representation to
\(L\) is a sum of copies of the regular representation on \(L\),
one for each right coset. Thus \(C_r^*L\to C_r^*G\) preserves
norms, spectra and the regular trace. This does not assert
injectivity of the induced map on \(K\)-theory.
\end{rem}

\begin{proof}[Proof of Theorem~\ref{thm:free}]
Take \(K=\Gamma\) of Corollary~\ref{cor:placement} with the
zero homomorphism. The placed graphs have unbounded orders,
so \(\Gamma\) is infinite. Propositions~\ref{prop:resolution}
and~\ref{prop:embedding} give the stated properties of \(G\).
The same vertex sets in \(G\) and the same finite set of steps
satisfy Definition~\ref{def:placement}. Apply
Theorem~\ref{thm:tensor} and Corollary~\ref{cor:free} to this
\(G\), with \(Z,X\) as in \eqref{eq:free-product}. In particular
the rational cokernels have dimension at least \(\aleph_0\).
The reverse inequality follows from countability of \(K\)-groups
of separable algebras, as in Section~\ref{sec:telescope}.
\end{proof}

\subsection{A nondiscrete example}
\label{sec:compact-factor}

Let \(L\) be any second countable compact group, for example
the circle. For \(G\times L\) use the product action on \(X\times L\),
with left translation on the last factor. This action is free.
The preceding split extension with \(D=\C\), tensored by \(C(L)\),
has ideal \(C_0(Z\times L)\). For any finite \(U\le G\), crossing
this ideal by \(U\times L\) gives
\[
   (C_0(Z)\rt U)\tens\Kc(L^2 L).
\]
Indeed the regular product representation separates the factors,
and \(C(L)\rt L=\Kc(L^2 L)\) by the translation action
(the integrated operators have continuous kernels, including
all continuous rank-one kernels). Its \(K\)-groups vanish.
The proper model for \(G\) with trivial \(L\)-action is a proper
model for the product: compact subgroups project to finite ones
in \(G\), and fixed sets are unchanged for those projections.
All cell stabilizers are of the displayed open form. Thus the
source for this ideal vanishes by the cell argument. Crossing
by the entire product gives \((C_0(Z)\rt G)\tens\Kc(L^2 L)\).
The same splitting as in \eqref{eq:split} proves that the
cokernel for \(C(X\times L)\) has countably infinite rational
dimension in each degree.

\part{Scalar classes and the action on the coefficient}
\label{part:scalar}
\section{Winding along a homomorphism}
\label{sec:winding}

Let \(G\) be countable discrete, \(A\) a separable unital
\(G\)-algebra, \(B=A\rt G\) and \(L=C_r^*G\).
We write \(\iota_A:L\to B\) for the map induced by the unit.
This part concerns classes coming from the scalar algebra.
The classes in Part~\ref{part:cone} were constructed directly
in a different coefficient algebra.

Let \(h:G\to\Z\) be a homomorphism, and let \(w\) denote the
positively oriented coordinate on \(\cir\). On \(B\) define
\[
 \gamma_h(a u_g)=a u_g\otimes w^{h(g)},\qquad
 W_h:K_i(B)\longrightarrow K_{i-1}(B)
\]
by composing \(\gamma_{h,*}\) with projection to the second
coordinate of
\begin{equation}
\label{eq:circle}
 K_i(B)\oplus K_{i-1}(B)\ \simeq\ K_i(B\otimes C(\cir)),
 \qquad (x,y)\longmapsto x\boxtimes[1]+y\boxtimes[w].
\end{equation}
Indeed evaluation at \(1\) splits by constants, and
\(C_0(\cir\setminus\{1\},B)\) is the suspension, oriented by
\(t\mapsto e^{2\pi it}\). For each \(\zeta\in\cir\) multiplication
of Fourier coefficients by \(\zeta^{h(g)}\) is implemented on the
regular representation by the diagonal character on the group
index. The automorphisms vary in point-norm topology by density
of polynomials. Hence \(\gamma_h\) is an isometric homomorphism.

\begin{prop}
\label{prop:winding}
Integrally \(W_h I_i(A)\subset I_{i-1}(A)\). If \(p\) is a
matrix projection over \(A\rt\ker h\) commuting with the diagonal
group unitary \(u_z\), then
\[
                W_h[1-p+p u_z]=h(z)[p].
\]
\end{prop}

\begin{proof}
Let \(D=A\otimes C(\cir)\) with action
\(\beta=\alpha\otimes1\). On the right module \(D_D\)
use left multiplication by \(A\) and the action
\[
                  g\cdot b=(1\otimes w^{h(g)})\beta_g(b).
\]
The central unitaries give a cocycle. The module inner product
is equivariant and the left action is by compact operators.
Together with the zero operator this gives an even
\(KK^G(A,D)\)-class. Its descent is the standard right module
over \(D\rt G=B\otimes C(\cir)\), with left action
\(\gamma_h\): on group sections the extra multiplier in
the action on the module occurs exactly at \(u_g\).
Thus \(\gamma_{h,*}\) sends \(I_i(A)\) into \(I_i(D)\).

The equivariantly split coefficient sequence
\(\Sigma A\to D\to A\) gives the same two coordinates
\eqref{eq:circle} on the proper source, by split exactness and
suspension in the second variable. Descent and cut-off commute
with the exterior products by \([1]\) and \([w]\) on the right.
Projection to winding therefore takes \(I_i(D)\) into
\(I_{i-1}(A)\). No quotient homomorphism on reduced group
algebras is needed.

Subgroup inclusion here is isometric by the regular
representation on cosets, with coefficient representations
precomposed by automorphisms on the different cosets.
Consequently \(\gamma_h(p)=p\otimes1\), and
\[
 \gamma_h(1-p+p u_z)
 =(1-p\otimes1+p\otimes w^{h(z)})
   ((1-p+p u_z)\otimes1).
\]
The second factor is constant. Multiplication represents addition
on \(K_1\); the first factor has the claimed winding, including
for zero or negative \(h(z)\).
\end{proof}

\section{A trace test with coefficients}
\label{sec:traces}

Let \(D\) be a separable unital algebra with a nonempty space
\(T(D)\) of tracial states. Denote by \(\widehat d\) the function
\(\theta\mapsto\theta_*(d)\) for \(d\in K_0(D)_{\Q}\).
Use ordinary, unnormalized matrix extensions of tracial states.
Set
\begin{equation}
\label{eq:constants}
 \cst(D)=\{c\in\R:\ \widehat d=c\text{ on }T(D)
                    \text{ for some }d\in K_0(D)_{\Q}\}.
\end{equation}
It is a countable rational vector space containing \(\Q\).
A covariant pair in \(D\) will mean a unital homomorphism
\(\pi:A\to D\) and a representation \(U:G\to\mathcal U(D)\)
with \(\pi(\alpha_g(a))=U_g\pi(a)U_g^*\).

\begin{lem}
\label{lem:exterior}
For trivial action on a separable \(D\) the rational assembly
image, in the order \(D\otimes L\), is the span of products
\(d\boxtimes v\), with \(d\in K_j(D)_{\Q}\) and
\(v\in I_{i-j}(\C)_{\Q}\).
\end{lem}

\begin{proof}
On a finite proper support \(V\) the exterior map
\[
 \bigoplus_{a+j=i} KK_a^G(C_0(V),\C)_{\Q}\otimes_{\Q}K_j(D)_{\Q}
      \longrightarrow KK_i^G(C_0(V),D)_{\Q}
\]
is an isomorphism. On \(G/U\) for \(U\) finite, the scalar
group is the representation ring in even degree and zero in
odd degree. The coefficient group is \(K_*(D\otimes C^*U)\)
by \eqref{eq:orbit}. The product with an irreducible
representation \(\rho\) inserts the class of \(D\) in the
dual block: the averaging projection on
\(\rho\otimes\sigma\) has rank one for \(\sigma=\rho^\vee\)
and zero for all other irreducibles. This is an isomorphism
by matrix stability. Suspension gives the relative cells.
Tensoring over \(\Q\) preserves exactness; the pair sequences
are natural for these exterior products with suspension on
the first factor. Apply the five lemma to the successive
skeleta and take the support colimit.

By descent and \eqref{eq:cutoff}, assembly of a product on the
source is the product of the scalar assembly and the coefficient
class. For a projection \(f\) in a matrix algebra over \(D\)
the descended module implements the corner \(b\mapsto b\otimes f\).
Differences and suspension give the other products. Switching
factors introduces \((-1)^{aj}\), which does not change the
span. This is a calculation on the proper source; no K\"unneth
formula on an analytic target has been assumed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trace}]
Give \(D\) the trivial action. The correspondence \(D_D\) with
left action \(\pi\), group action \(b\mapsto U_g b\) and zero
operator defines a class in \(KK^G(A,D)\). Its descent has
right module \(D\otimes L\) and left action
\begin{equation}
\label{eq:twist}
 \Delta_{\pi,U}:B\longrightarrow D\otimes L,\qquad
 a u_g\longmapsto\pi(a)U_g\otimes\lambda_g .
\end{equation}
Indeed the section \(b\) supported at \(g\) corresponds to
\(b\otimes\lambda_g\); its inner product with \(c\) at \(k\)
is \(b^*c\otimes\lambda_{g^{-1}k}\). To check the norm directly,
represent \(D\) faithfully and regularly induce its composition
with \(\pi\). Conjugation by the diagonal unitary with entry
\(U_k\) at \(k\) gives exactly \eqref{eq:twist}. This norm is
bounded by the reduced norm even for nonfaithful \(\pi\), by
tensoring the regular Hilbert \(A\)-module with that representation.

Let \(x\in I_0(A)_{\Q}\). By naturality,
\(\Delta_{\pi,U,*}x\) is assembled with trivial coefficient \(D\).
Choose a finite exterior decomposition by
Lemma~\ref{lem:exterior} before choosing a trace.
For \(\theta\in T(D)\), even--even products pair with
\(\theta\otimes\tau_G\) to
\(\widehat d(\theta)\tau_{G,*}(v)\).
Odd--odd products pair to zero. Indeed matrix unitaries in the
two factors define commuting unitaries in the tensor product,
hence a homomorphism from \(C(\cir^2)\) into a matrix algebra.
The product of the two circle classes has rank zero at every
point since evaluation kills each odd generator. The pulled-back
trace integrates this rank difference against a finite measure.

Now impose \textup{(T)}. All the multipliers \(\tau_{G,*}(v)\)
are rational. The sum of the corresponding multiples of the
even \(d\)'s is one class \(d_x\in K_0(D)_{\Q}\).
Taking the identity coefficient in \eqref{eq:twist} gives
\begin{equation}
\label{eq:test}
  (\theta\pi\circ E_A)_*(x)
      =(\theta\otimes\tau_G)_*\Delta_{\pi,U,*}(x)
      =\widehat d_x(\theta)\qquad(\theta\in T(D)).
\end{equation}
Here \(E_A:B\to A\) is the regular expectation; the composition
with the invariant trace \(\theta\pi\) is a trace, as can be
checked on products of Fourier monomials. On the unit image of
a scalar class the left side is constant.

For the universal test take \(P=A\rtimes_{\max}G\) and its
canonical pair. Every trace on \(P\) restricts to an invariant
trace on \(A\). Conversely any such state \(\varphi\) extends
by \(\varphi E_A\) after reduction, so \(T(P)\ne\varnothing\)
exactly when \(A\) has an invariant tracial state.
Every other pair integrates to a unital homomorphism
\(P\to D\), and pulling traces back shows that the image of
the one witness in \(K_0(P)_{\Q}\) works for that pair.
The witness is not asserted to be a lift under reduction.
For odd classes first apply Proposition~\ref{prop:winding}.
Its operation commutes with the unit map by the formula on
Fourier sums. This proves all the stated tests.
\end{proof}

\begin{prop}
\label{prop:generic}
For any countable set \(V\subset\R\) there is a dense
\(G_\delta\) set of \(\theta\in T(D)\) such that
\[
 V\cap\theta_*K_0(D)_{\Q}=V\cap\cst(D).
\]
In particular \(\cst(D)=\bigcap_{\theta\in T(D)}\theta_*K_0(D)_{\Q}\).
\end{prop}

\begin{proof}
For each \(v\in V\) and \(d\in K_0(D)_{\Q}\), the set defined
by \(\widehat d(\theta)=v\) is closed. Unless it is all of
\(T(D)\), it has empty relative interior: join any point of
the set to a point outside by a line segment and use affinity.
The compact trace space is a Baire space. Remove the countable
union of the proper such level sets. At every remaining trace
any represented \(v\in V\) is represented constantly, proving
the claim. Take singletons for the last assertion.
\end{proof}

In particular we can take \(V=\tau_{G,*}K_0(L)_{\Q}\).
Hence one suitable trace tests all finite rational combinations
of scalar classes at once. This does not mean that every
individual trace has this property.

\section{Passing to a stage}
\label{sec:stages}

For \(\xi\in K_i(L)_{\Q}\) define its scalar number by
\[
 c(\xi)=
 \begin{cases}
  \tau_{G,*}(\xi)&i=0,\\
  \tau_{G,*}(W_h\xi)&i=1 .
 \end{cases}
\]
We continue to assume \textup{(T)} for the trace tests.

\begin{prop}
\label{prop:stages}
Let \(A\to A'\) be a unital equivariant homomorphism, where
\(A'=\overline{\bigcup_n A_n}\) is an increasing union of
invariant subalgebras with the same unit. Suppose \(A_n\)
has a unital covariant pair in a separable unital tracial
algebra \(D_n\). If \(\iota_{A,*}\xi\in I_i(A)_{\Q}\), then
\begin{equation}
\label{eq:tail}
             c(\xi)\in\bigcup_m\bigcap_{n\ge m}\cst(D_n).
\end{equation}
\end{prop}

\begin{proof}
Push the relation to \(A'\). The proper source commutes with
the increasing limit. This follows on orbits by \eqref{eq:orbit}
and continuity of \(K\)-theory, then on cells and finite
supports by suspension and the pair sequences, and finally
by commuting the two colimits. The crossed products also
form an increasing limit since reduced crossing preserves
inclusions and the union of the finite sums is dense.

Lift an assembling class to some stage. Its assembly minus
the scalar unit image may be nonzero there, but is zero in
the rational target limit. Thus it vanishes at a later stage,
and thereafter at every stage. One stage works for the whole
finite relation. Apply Theorem~\ref{thm:trace} at these stages.
\end{proof}

\subsection{Approximate tests}

There is another way to obtain \eqref{eq:tail}. Let
\(Q=\prod_n D_n/\bigoplus_n D_n\), with the norm-null ideal,
and let \(\pi:A\to Q\) be a unital homomorphism covariant
for the images \(U_g\) of a sequence of genuine unitary
representations \(U_n:G\to\mathcal U(D_n)\). For example
one may have contractive unital linear maps to the \(D_n\)
which preserve products and adjoints and satisfy covariance
up to errors going to zero in norm for each input.
Write \(D\subset Q\) for the separable algebra generated by
these images and \(\pi(A)\). It admits a trace by restriction
of an ultralimit of tracial states. Even without any further
condition Theorem~\ref{thm:trace} applies to \(D\).

\begin{prop}
\label{prop:approximate}
Suppose in addition that the following formula on algebraic
tensors is continuous for the spatial norm:
\begin{equation}
\label{eq:spatial}
 D\tens L\ \longrightarrow\
 \frac{\prod_n(D_n\tens L)}{\bigoplus_n(D_n\tens L)},\qquad
 d\otimes b\longmapsto [(d_n\otimes b)_n],\qquad d=[(d_n)].
\end{equation}
Then an assembled scalar unit relation implies \eqref{eq:tail}.
This continuity holds, for example, if the inverse image
\(\widetilde D\) of \(D\) in \(\prod_n D_n\) admits a
completely positive contractive section of its quotient to \(D\).
\end{prop}

\begin{proof}
A change of lift is norm-null, so the algebraic formula is
well defined. A section as specified, tensored with \(1_L\)
as the identity map, gives the required bound after taking the
coordinate quotient. We do not assert automatic continuity.

By winding it suffices to take \(i=0\). Decompose the twisted
unit class in \(K_0(D\tens L)_{\Q}\) as a sum of products
as in Lemma~\ref{lem:exterior}. Lift each coefficient
\(K\)-class to \(\widetilde D\). Indeed, for matrix projections
choose self-adjoint lifts. Their defects go to zero in the
coordinates, so spectral cutting on a tail and zero projections
on the finite head give projections in the same quotient class.
For unitaries use polar correction on a tail and identities on
the head. Pass to differences and fractions.

After \eqref{eq:spatial}, the twisted scalar class lifts to
the product via the honest homomorphisms
\(\lambda_g\mapsto U_n(g)\otimes\lambda_g\) of
\eqref{eq:twist}. The exterior decomposition also lifts,
by naturality, using the lifted coefficient classes and the
coordinate map from \(\widetilde D\tens L\) to the product.
These two lifts agree in rational \(K\)-theory of the quotient.
The quotient is the inductive limit of the tail products with
maps deleting the first coordinate, since its norm is the
limsup norm. By continuity, the two classes agree in the
rational \(K\)-group of a tail product, and hence in every
coordinate there. This avoids identifying the \(K\)-theory
of a product with the product of the \(K\)-groups.

Pair each coordinate equality with \(\theta_n\otimes\tau_G\)
as in \eqref{eq:test}. The left side is exactly \(c(\xi)\);
the right side is given by a single rational \(K_0(D_n)\)-class
for all \(\theta_n\). This proves \eqref{eq:tail}.
\end{proof}

\subsection{A limitation of the global trace test}
\label{sec:af}

Fix any countable discrete \(G\). There is a separable unital
AF algebra \(A\) with trivial action such that \(\cst(D)\)
contains \(\tau_{G,*}K_0(L)_{\Q}\) for \emph{every} unital
tracial test of \(A\).

First realize \(0<t<1\) as the value at every tracial state
of one projection in a unital AF algebra. For \(t=a/b\) use
rank \(a\) in \(M_b\). For irrational \(t\) start with the
fractions \(a/b=0/1<c/d=1/1\) and the projection \((0,1)\)
in \(M_b\oplus M_d\). Insert the mediant
\((a+c)/(b+d)\) and retain the subinterval containing \(t\).
If the lower endpoint remains, use the unital embedding
\[
       (x,y)\longmapsto(x,\operatorname{diag}(x,y))
                \in M_b\oplus M_{b+d};
\]
otherwise use \((\operatorname{diag}(x,y),y)\).
The ranks in the two summands give the numerators at each
stage. Since \(bc-ad=1\) persists, the interval lengths
\(1/(bd)\) tend to zero as the denominator sum increases.
The compact trace simplexes have a compatible family by the
finite intersection property, restricting from the latest
stage of any finite list. Every trace on the limit evaluates
the projection between the two endpoints at every stage,
hence at \(t\).

Take the unital infinite tensor product of one such algebra
for each nonzero fractional part in the countable scalar range,
using \(\C\) for an empty list. This is AF by finite-stage
approximation and has a product trace. Every tracial state
restricts to a tracial state on each factor. Adding integer
multiples of the unit class realizes the full range by constant
functions on \(T(A)\), and these constants pass under every
unital map to a tracial \(D\).

In contrast, apply Proposition~\ref{prop:stages} to the
finite-dimensional stages of \(A\), testing by any matrix
summand with trivial representation of \(G\). The right side
of \eqref{eq:tail} is now \(\Q\). Under \textup{(T)} this
excludes every irrational scalar number, even though the
global constant condition detects none of them.

\section{A family of compact dynamical systems}
\label{sec:systems}

The remaining question is whether an assembled relation can
be tested when the coefficient itself has large trace range.
Here is a criterion using exterior products rather than
numerical evaluation. Write
\[
 \beta_{D,L}: K_*(D)_{\Q}\otimes_{\Q}K_*(L)_{\Q}
          \longrightarrow K_*(D\tens L)_{\Q}
\]
for the graded exterior product.

\begin{lem}
\label{lem:split-tensor}
Suppose there is a unital covariant pair \((\pi,U)\) for \(A\)
in \(D\) such that \([1_D]\ne0\) in \(K_0(D)_{\Q}\) and
\(\beta_{D,L}\) is injective. Let \(M\le G\) be a subgroup
on which \(U\) is trivial. For any scalar class \(\xi\) in the
image of \(K_*(C_r^*M)_{\Q}\to K_*(L)_{\Q}\),
\[
       \iota_{A,*}\xi\in I_*(A)_{\Q}
           \quad\Longrightarrow\quad \xi\in I_*(\C)_{\Q}.
\]
This assertion does not require \textup{(T)}.
\end{lem}

\begin{proof}
On \(C_r^*M\) the composite twist of the unit map is
\(b\mapsto1_D\otimes b\). By Lemma~\ref{lem:exterior}, the
product of \([1_D]\) and \(\xi\) belongs to the image of the
subspace with second factor \(I_*(\C)_{\Q}\). By injectivity
this holds in the algebraic tensor product. Apply a rational
linear functional on \(K_0(D)_{\Q}\) taking \([1_D]\) to
one, extended by zero on \(K_1(D)_{\Q}\).
\end{proof}

\begin{lem}
\label{lem:systems}
Let \(Y\) be a nonempty compact metrizable space and let a
homeomorphism induce the action \(\alpha\) of \(\Z\) on \(C(Y)\).
Then \(D=C(Y)\rt\Z\) has \([1_D]\ne0\) rationally and
\(\beta_{D,L}\) is an isomorphism for any separable \(L\).
\end{lem}

\begin{proof}
A weak-star cluster point of the Ces\`aro averages of the
translates of a point mass gives an invariant probability.
Composition with the expectation gives a tracial state on
\(D\), proving the unit assertion.

We include the exterior product argument since \(L\) need not
be exact. First take a finite CW complex \(P\) instead of \(Y\).
The formula for \(C(P)\) follows by induction over cells.
On a point it is immediate and on the open cells use suspension.
For a closed subcomplex the corresponding sequence of
\(L\)-valued function algebras is exact: restriction has dense,
hence full, range using scalar extensions and elementary tensors.
The product maps commute with the pair boundary, using the
first-variable suspension convention. Apply the five lemma to
the rational sequences.

Embed \(Y\) as a closed subset of \([0,1]^{\N}\). Let \(P_n\)
be the union of the closed dyadic cubes of side \(2^{-n}\)
in the first \(n\) coordinates meeting the projection of \(Y\).
Projection maps \(P_{n+1}\) into \(P_n\), and \(Y\) is the
inverse limit: every finite coordinate projection of a compatible
point is approximated arbitrarily closely by those of points of
\(Y\). For \(L\)-valued functions,
\[
                  C(Y,L)=\varinjlim_n C(P_n,L).
\]
Indeed the images of the later \(P_m\) in \(P_n\) decrease to
the projection of \(Y\) by compactness. Hence the limit of the
supremum norms is the norm on \(Y\). Functions of finitely many
coordinates times elements of \(L\) span a dense subspace by
Stone--Weierstrass and finite partitions of unity. Applying
this also to scalars proves the formula for \(C(Y)\) by
\(K\)-continuity.

Finally apply the Pimsner--Voiculescu sequence \cite{PV}
to \(C(Y)\) with action \(\alpha\), and to \(C(Y)\tens L\)
with action \(\alpha\otimes1\). In the latter sequence the
crossed product is \(D\tens L\) by the regular representation.
The graded exterior product compares the sequence for \(C(Y)\),
tensored over \(\Q\) with \(K_*(L)_{\Q}\), with the rational
second sequence. The maps \(1-\alpha_*\) commute with exterior
products. For the boundary, the Toeplitz extension tensored
with \(L\) is the Toeplitz extension for \(\alpha\otimes1\):
it stays exact by its completely positive contractive section,
and the Toeplitz generators in the spatial representation give
the identification. Use naturality of exterior products for
this extension, with the suspension kept on the first factor.
Since the other terms are isomorphic, the five lemma gives
the result for \(D\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:both}]
Assume \textup{(S)} and \textup{(T)}. Choose \(H_0,p,s\)
as in \textup{(S)} and set
\[
 H=\Gamma\times\bigoplus_{j\ge1}H_0,\qquad
 K=H\times\langle z\rangle.
\]
Use Proposition~\ref{prop:embedding} with \(h_K\) the projection
onto the last factor. This gives one group \(G\) with a character
\(h\) killing \(H\) and \(h(z)=1\). The placements of
Corollary~\ref{cor:placement} are still available in this
group. No torsion-free assertion is made for this choice of \(G\).

Write \(p_j\) for the copy of \(p\) in coordinate \(j\).
In \(C_r^*G\) take
\begin{equation}
\label{eq:power}
     P_n=p_1\cdots p_n,\qquad v_n=1-P_n+P_n\lambda_z .
\end{equation}
The factors of \(P_n\) commute and each commutes with \(\lambda_z\).
The regular representation on a finite product is the tensor
product of the regular representations. By Remark~\ref{rem:cosets}
\(\tau_G(P_n)=s^n\).
A finite rational relation on \([P_n]\) modulo \(I_0(\C)_{\Q}\)
would give \(\sum_{n\ge1}a_ns^n\in\Q\) by \textup{(T)}
for the ambient group. Transcendence forces all \(a_n=0\).
Since \(W_h[v_n]=[P_n]\), the odd classes are independent
modulo \(I_1(\C)_{\Q}\) as well.

Now let \(A=C(Y)\) with the action through \(h\), for any
system of Lemma~\ref{lem:systems}. Use the canonical inclusion
\(A\to D\) and \(U_g=u^{h(g)}\), where \(u\) implements the
generator of \(\Z\) in \(D\). An assembled unit relation
on the \([P_n]\) would be assembled already for scalars by
Lemma~\ref{lem:split-tensor} with \(M=H\).
For the odd classes first apply \(W_h\) on coefficients to
recover the even relation. These implications work for
the same group and all such systems. Countability of the
target \(K\)-groups gives the asserted upper bounds.
\end{proof}

\begin{samepage}
\begin{example}
An irrational rotation of \(\cir\) has no finite orbit, so
this \(G\)-action on \(C(\cir)\) admits no nonzero unital
finite-dimensional covariant representation. Indeed its
finite set of point characters would be invariant, and \(h\)
is onto. Lemma~\ref{lem:systems} uses the rotation algebra
to test the inflated \(G\)-action.
\end{example}
\end{samepage}

\section{What the traces and winding numbers miss}
\label{sec:invisible}

We return to the torsion-free group of Theorem~\ref{thm:free}.
The classes of \eqref{eq:power} were detected by a tracial
pairing after possibly taking a winding number. The families
of Part~\ref{part:cone} give a different answer to both tests.

\begin{prop}
\label{prop:invisible}
Take \(G,X,Z,D\) as in Theorem~\ref{thm:free}\textup{(3)}.
For either of its two coefficients use the classes constructed
from the unit of \(D\), denoting the odd classes by \(b_k\)
and their even suspensions in the other summand by \(a_k\).
For every tracial state \(\theta\) of the reduced target and
every homomorphism \(h:G\to\Z\) we have
\[
             \theta_*(a_k)=0,\qquad W_h(b_k)=0 .
\]
For the nonunital coefficient, winding is defined by
\eqref{eq:circle} with the same formula on finite sums.
\end{prop}

\begin{proof}
The formulas for \(\gamma_h\) and the split circle sequence
work for nonunital algebras as well. In the HNN presentation
of Proposition~\ref{prop:embedding} used for
Theorem~\ref{thm:free} we have \(K=\Gamma\) and \(m_i=1\)
for all \(i\). Every \(h\) takes \(a,b\) to the same integer
by the relation at \(i=0\). The remaining relations give
\(h(b)=h(k_i)+h(a)\), so \(h\) kills \(\Gamma\).
Thus all steps in \eqref{eq:graph-laplacian} belong to
\(\ker h\). The circle action fixes \(L\), its kernel projection,
the masks and the projections \(p_k\). By the coefficientwise
cone identification it fixes \(z_k=(p_k,0)\) in the first cone,
and hence the unitary loop
\[
           t\longmapsto 1+(e^{2\pi it}-1)z_k
\]
in the unitization of the suspended first cone. Its image in
the second cone represents \(\ell[z_k]\). For the unit class
the product of \eqref{eq:fixed} is simply the map
\(x\mapsto x\otimes 1\) followed by inclusion. This map and
passage to the compact coefficient intertwine the circle actions. The
resulting unitary is constant in the \emph{winding} variable
even though it varies in \(t\). This proves the odd assertion.

For any \(C^*\)-algebra \(R\), every bounded positive trace on
\(\Sigma R\) is zero on \(K_0(\Sigma R)\).
Indeed take a matrix projection \(e(t)\) over the unitization,
with common scalar part \(e_0=e(0)=e(1)\). Traverse \(e\)
on a nondegenerate closed interval \(J\subset(0,1)\) by linear rescaling
and put \(e_0\) elsewhere. The resulting \(e_J\) is homotopic
to \(e\) by continuously moving the endpoints. Hence the trace
of \(e_J-e_0\) is independent of \(J\), using the extension
of the trace to the unitization. For arbitrarily many disjoint
intervals the norm of the sum of these differences is at most
\(\norm{e-e_0}\). Boundedness of the matrix trace forces the
common value to be zero. Such differences generate the group.

Each \(a_k\) is the image of a class in \(K_0(\Sigma F_r)\)
by the homomorphisms just used, now on the suspension summand.
Pulling \(\theta\) back gives the requisite bounded trace.
\end{proof}

In particular, for the compact coefficient the necessary
condition of Theorem~\ref{thm:trace} is satisfied with the
zero witness on these even classes and on the windings of
the odd ones. The ranks in \eqref{eq:ranks} detect the missing classes.

\begin{theindex}
\item \emph{action}
\subitem compact and free, \pageref{eq:free-product}
\subitem on an auxiliary algebra, \pageref{thm:tensor}
\subitem through a character, \pageref{sec:systems}
\item \emph{AF algebra}, \pageref{sec:af}
\item \emph{alphabet}, \pageref{eq:alphabet}
\item \emph{assembly map}, \pageref{eq:assembly}
\subitem cokernel, \pageref{eq:compare}, \pageref{eq:split}
\subitem kernel, \pageref{eq:criterion}
\subitem proper coefficients, \pageref{sec:comparison}
\indexspace
\item \emph{Bass--Serre tree}, \pageref{prop:embedding}
\item \emph{Baum--Connes conjecture}, \pageref{sec:intro}
\indexspace
\item \emph{Cayley graph}, \pageref{eq:presentation}
\item \emph{character}, \pageref{sec:embedding}, \pageref{sec:winding}
\item \emph{cohomological dimension}, \pageref{eq:resolution}
\item \emph{compact open subgroup}, \pageref{eq:orbit}
\item \emph{conditional expectation}, \pageref{prop:ghost}
\item \emph{covariant pair}, \pageref{eq:twist}
\item \emph{cycle module}, \pageref{eq:cyclemap}
\indexspace
\item \emph{double cone}, \pageref{eq:double-cone}
\indexspace
\item \emph{exact crossed product}, \pageref{lem:cones}
\item \emph{expander}, \pageref{prop:finite-graphs}
\item \emph{exterior product}, \pageref{lem:exterior}
\indexspace
\item \emph{fixed algebra}, \pageref{eq:fixed}
\item \emph{free resolution}, \pageref{eq:resolution}
\newpage
\item \emph{ghost projection}, \pageref{prop:ghost}
\item \emph{girth}, \pageref{eq:expander-input}
\item \emph{graph Laplacian}, \pageref{eq:graph-laplacian}
\indexspace
\item \emph{HNN extension}, \pageref{prop:embedding}
\indexspace
\item \emph{K\"unneth formula}, \pageref{lem:systems}
\indexspace
\item \emph{local lemma}, \pageref{lem:conditioning}, \pageref{lem:local}
\item \emph{long path property}, \pageref{def:long-paths}
\indexspace
\item \emph{mapping cone}, \pageref{sec:cones}
\indexspace
\item \emph{placement}, \pageref{def:placement}
\item \emph{proper support}, \pageref{eq:cutoff}
\indexspace
\item \emph{rank}, \pageref{eq:ranks}
\indexspace
\item \emph{spherical diagram}, \pageref{prop:resolution}
\item \emph{suspension}, \pageref{eq:loop}, \pageref{eq:circle}
\indexspace
\item \emph{telescope}, \pageref{eq:tel}
\item \emph{torsion}, \pageref{sec:cycles}
\item \emph{trace}
\subitem constant range, \pageref{eq:constants}
\subitem generic, \pageref{prop:generic}
\subitem of an assembled class, \pageref{eq:test}
\subitem vanishing on the cone classes, \pageref{prop:invisible}
\indexspace
\item \emph{vertex separation}, \pageref{prop:injection}
\indexspace
\item \emph{winding}, \pageref{prop:winding}, \pageref{prop:invisible}
\end{theindex}

\end{document}